\documentclass[11pt]{article}
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\hypersetup{pdftitle={Fourier mass of multiply traversed convex boundaries},
  pdfauthor={Kerem Kat}}
\newcommand{\R}{\mathbb R}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}

\title{Fourier mass of multiply traversed convex boundaries}
\author{Kerem Kat\\[2pt] \small Independent Researcher\\ \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How little Fourier mass can a counterclockwise traversal of a
convex curve place in the frequencies from zero to its degree $k$?
For a bounded convex domain containing the origin, the infimum
is asymptotic to $b^2/(4S_2 k^3)$. Here $b$ is the least essential
boundary speed of the conformal map taking zero to zero, and $S_2$
is the sharp squared autocorrelation integral on the unit interval
with quadratic lag weight. This law includes polygons.
Over all targets at distance at least one from zero the sharp
asymptotic is $1/(16S_2 k^3)$, answering Sheil-Small's question
on the decay rate. For the full nonnegative spectrum the order
is $k^{-2}$ and a mean of the conformal speed replaces its minimum.
For the modes $1-q,\ldots,k$ with $1\le q\le k$, the sharp
uniform order at unit distance is $q^2/k^3$. When $q/k$ tends
to one, expanding disks give an exact limiting constant in terms
of the unweighted autocorrelation integral.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 42A16, 30C45, 42A38.\par
\par}

\section{Introduction}\label{sec:introduction}

A circle traversed counterclockwise $k$ times at constant speed has
all its Fourier mass at frequency $k$. By varying the speed one
can move almost all the mass to negative frequencies. How much
must remain in the band $0,\ldots,k$? We answer this question
asymptotically for every convex boundary and determine the
sharp cost of allowing the boundary to vary with the degree.

Let $\Omega$ be a bounded convex domain containing zero. Fix a
conformal map $F$ of the unit disk onto $\Omega$ with $F(0)=0$.
For $k\ge1$ consider $g(t)=F(e^{i\phi(t)})$ with $\phi$ continuous,
strictly increasing and satisfying $\phi(t+2\pi)=\phi(t)+2\pi k$.
These maps trace $\partial\Omega$ counterclockwise $k$ times. Put
\[
 c_j(g)=\int_0^{2\pi}g(t)e^{-ijt}\,\frac{dt}{2\pi},
 \qquad\delta_k(\Omega)=\inf_g\sum_{j=0}^k|c_j(g)|^2 .
\]
Shapiro \cite[Problem~5.41]{andersonbarthbrannan1977} asked
whether the infimum is positive for the unit circle at each
fixed degree. Hall \cite[Theorems~1 and~2]{hall1982shapiro}
proved this for degrees one and two. Sheil-Small
\cite[pp.~513--514]{sheilsmall1985} proved the stronger estimate
$\delta_k(\Omega)\ge d_\Omega^2 S(k)$ for every convex target,
where $d_\Omega=\operatorname{dist}(0,\partial\Omega)$ and
$S(k)>0$ is independent of the target. He obtained an exponential
lower bound and asked for the decay rate of the best $S(k)$.

Our answer involves two constants on the unit interval.
For $f\in L^2([0,1];\mathbb C)$ extended by zero, set
$a_f(s)=\int_{\mathbb R}f(x+s)\overline{f(x)}\,dx$ and put
\begin{equation}\label{eq:sharp-power}
 J_p(f)=\int_0^1 s^p |a_f(s)|^2\,ds,\qquad
 S_p=\sup_{\|f\|_2=1}J_p(f)\qquad (p=0,2).
\end{equation}
We use $S=S_2$ and $C_1=1/(4S_2)$ throughout. Both suprema are
positive by testing $f=1$ and finite since $|a_f|\le\|f\|_2^2$.
Write $dm=dt/(2\pi)$ on the circle $\mathbb T$.

\paragraph{The rate in Sheil-Small's problem.}
Hall's staircase for the circle gives an upper bound of order
$k^{-2}$ \cite[Theorem~2 and \S5]{hall1986hurwitz}. His lower
bound of order $k^{-3}$ in \cite[Theorem~1]{hall1986hurwitz}
measures the longer window $1-k,\ldots,k$, with a variable
modulus bounded away from zero. It does not bound the mass
in $0,\ldots,k$ from below. For this shorter window we prove
\[
 \delta_k(\Omega)\ge
 \frac{d_\Omega^2}{1+16(N^3/7+N/10)}
 \qquad(N=k+1,\ k\ge1)
\]
in Corollary~\ref{cor:target-uniform}. The leading constant
for the best $S(k)$ is one quarter of the constant for the unit
disk. More precisely, Theorem~\ref{thm:uniform-convex-law} gives
\[
 \lim_{k\to\infty} k^3 \inf_\Omega
      \frac{\delta_k(\Omega)}{d_\Omega^2}=\frac1{16S_2}.
\]
The lower bound is uniform even as the diameter diverges.
Disks of increasing radius with $d_\Omega=1$ approach the sharp
constant.

This also gives the rate in the full setting of
\cite[pp.~513--514, (1.7)]{sheilsmall1985}. If zero lies outside
$\overline\Omega$, the mean $c_0(g)$ belongs to $\overline\Omega$
by convexity, so $|c_0(g)|\ge d_\Omega$. Such targets cannot
lower the asymptotic constant. When $d_\Omega=0$ the lower
bound is trivial. A nondecreasing lift on an interval with
increase at most $2\pi k$ can be completed by the missing jump
at the seam. This changes no Fourier coefficient and places the
traversal in the relaxation of Section~\ref{sec:convex-targets}.

For each fixed target containing zero we get a more precise law.

\begin{theorem}[Fourier mass of a convex boundary]\label{thm:convex-law}
For every such $\Omega$ the least Fourier mass satisfies
\[
 \lim_{k\to\infty} k^3\delta_k(\Omega)
  =\frac{b^2}{4S_2},\qquad
 b=\operatorname*{ess\,inf}_{t}|F'(e^{it})|>0 ,
\]
where the derivative is evaluated by radial limits.
\end{theorem}

Theorem~\ref{thm:convex-targets} proves this law together with
estimates for near minimizers. Only the least essential speed
of the conformal parametrization enters the answer. In particular,
the formula applies without a smoothness hypothesis on the boundary.
For comparison, Theorem~\ref{thm:half-convex} gives
\[
 \lim_{k\to\infty} k^2\inf_\phi \sum_{j\ge0}|c_j(F(e^{i\phi}))|^2
 =\frac{\pi^2}{6}\left(\int_{\mathbb T}|F'|^{2/3}\,dm\right)^3 .
\]
In this case optimal sampling distributes the arcs according to
the conformal speed raised to the power $2/3$. The proof also
identifies the limiting traversal of every asymptotically
minimizing sequence.

When the measured band extends to the left, its dependence on the
target changes again. Write $W_{k,\Omega}(q)$ for the infimum
of $\sum_{j=1-q}^k|c_j(g)|^2$ over the same traversals. Uniformly for
$1\le q\le k$ this infimum has order $d_\Omega^2 q^2/k^3$
(Theorem~\ref{thm:convex-window-order}). For the disks
$\Omega_R=\{w:|w-(1-R)|<R\}$, Theorem~\ref{thm:disk-full} gives
\[
 \lim_{\substack{k,R\to\infty\\q/k\to1}}
    k W_{k,\Omega_R}(q)=\frac{1}{2S_0}.
\]
Thus the same family of autocorrelation inequalities enters at
two different powers. The factor $b^2$ in
Theorem~\ref{thm:convex-law} fails for these longer bands even
for some fixed disks (Corollary~\ref{cor:disk-counterexample}).

\begin{example}[Disks]\label{ex:ac-disks}
For a disk with center $a$ and radius $R>|a|$ take $c=a/R$.
The map $F(z)=a+R(z-c)/(1-\bar c z)$ has the prescribed
normalization. Its derivative has least boundary modulus
$b=R(1-|c|)/(1+|c|)$, so
\[
 \lim_{k\to\infty}k^3\delta_k(\Omega)
     =C_1 R^2\left(\frac{R-|a|}{R+|a|}\right)^2 .
\]
The unit disk centered at zero gives exactly $C_1$.
\end{example}

\begin{example}[Regular polygons]\label{ex:ac-polygons}
Take a regular $m$-gon centered at zero with circumradius $R$,
$m\ge3$, and a vertex at $R$. Normalize $F'(0)>0$. Symmetry
gives $F(1)=R$ and places the preimages of the vertices at the
$m$th roots of unity. Each turn is $2\pi/m$, so the derivative
formula \eqref{eq:target-turn} gives
$F'(z)=F'(0)(1-z^m)^{-2/m}$ with the branch equal to one at zero.
Writing $I_m=\int_0^1(1-t^m)^{-2/m}\,dt$ yields $F'(0)=R/I_m$.
The least speed occurs halfway between consecutive prevertices.
Thus
\[
 \lim_{k\to\infty} k^3\delta_k(\Omega)
     =C_1\,2^{-4/m}R^2/I_m^2 .
\]
\end{example}

\paragraph{How the proofs fit together.}
Section~\ref{sec:convex-targets} treats the band $0,\ldots,k$.
A staircase can move clockwise by a small step while its lift
moves counterclockwise by almost one turn. We choose these steps
by a finite moment problem. In the reverse direction, support
lines to the boundary give a test for every traversal. The same
weighted sum of squared correlations controls the two arguments.
Keeping only the distance to the boundary in the test gives
the bound uniform over convex domains.

For the full nonnegative spectrum, Section~\ref{sec:half-convex}
uses local oscillations on short arcs. The allocation of arcs is
then part of the minimization. Section~\ref{sec:convex-window-order}
returns to finite windows and uses the additional negative modes
to strengthen the support line test. Sections~\ref{sec:disk-window}
and~\ref{sec:disk-full} study the case where the two sides of the
window have nearly equal length. For expanding disks the test
reduces to a real moment problem, which accounts for the change
from $S_2$ to $S_0$.

\begin{table}[htbp]
\centering\small
\caption{How the target enters each estimate. Here $b$ is the least
essential boundary speed and $d_\Omega$ the distance to the boundary.}
\label{tab:proofs}
\begin{tabular}{@{}lll@{}}
\toprule
Problem & Main step & Proof location\\
\midrule
Fixed $\Omega$, factor $b^2$ & Prescribed moments & Theorem~\ref{thm:convex-targets}\\
Uniform in $\Omega$, scale $d_\Omega^2$ & Supporting lines & Theorem~\ref{thm:uniform-convex-law}\\
All nonnegative modes & Allocation of short arcs & Theorem~\ref{thm:half-convex}\\
Modes $1-q,\ldots,k$ & Weighted test & Theorem~\ref{thm:convex-window-order}\\
Disks, $R\to\infty$, $q/k\to1$ & Real moments & Theorem~\ref{thm:disk-full}\\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier
\noindent\begin{minipage}{\linewidth}
\tableofcontents
\end{minipage}

\section{Fourier mass of convex boundary traversals}
\label{sec:convex-targets}

Keep the notation of the introduction. The conformal map $F$
extends homeomorphically to the boundary since $\partial\Omega$
is a Jordan curve. Besides the original traversals we allow
relaxed traversals $g(t)=F(e^{i\phi(t)})$ with nondecreasing
right-continuous lifts of the same increment $2\pi k$. Write
\[
 E_k(g)=\sum_{j=0}^k|c_j(g)|^2,\qquad
 \delta_k(\Omega)=\inf_g E_k(g).
\]
Both classes give the same infimum. Indeed convolution of a lift
with a smooth approximate identity followed by mixing in a small
positive fraction of $kt$ gives convergence at all continuity
points, hence convergence of the traversals in $L^2$.

We use $N=k+1$ for the number of frequencies measured, also
the number of plateaus in the upper construction. Its moment
matrix has one extra row and column, so its size is $n=N+1=k+2$.
The lower bound uses $N$ directly.

\begin{theorem}[Sharp convex law and near-minimizing traversals]\label{thm:convex-targets}
For every such domain, with $b=\operatorname*{ess\,inf}_t
|F'(e^{it})|$ defined using radial limits, one has
\[
                 \lim_{k\to\infty}k^3\delta_k(\Omega)=C_1b^2 .
\]
The same limit holds if the infimum is restricted to staircases
of $k+1$ nonempty plateaus whose values go clockwise once around
the boundary in cyclic order. For $N=k+1$ and $N^3 E_k(g)\le A_0$,
every relaxed traversal satisfies
\begin{equation}\label{eq:target-lower}
 N^3 E_k(g)\ge
 \frac{4C_1 b^2}{(1+|c_{-1}(g)|/|F'(0)|)^2}
           -C_{\Omega,A_0}(\log N/N)^{1/3}.
\end{equation}
If $k^3(E_k(g)-\delta_k(\Omega))\to0$, every subsequence
admits a further subsequence converging weakly in $L^2$ to
$F(\xi e^{-it})$ for some $|\xi|=1$. The convergence is strong
when $\Omega$ is strictly convex.
\end{theorem}

\paragraph{Strategy for the upper bound.}
Each clockwise step of the trial staircase can be replaced in
the lift by the complementary positive step. With $k+1$ steps
and one clockwise turn, the lift then has degree $k$.
We first sample a maximizer of $J_2$ to construct a singular
Toeplitz matrix. Its representing measure gives nodes for a
circle. To transfer these nodes to $\partial\Omega$ we prescribe
one vertex of an inscribed polygon and solve for its turns.
The quotient of the two node polynomials converges to a normalized
conformal derivative. We need this convergence on arcs of
length comparable to $1/k$ around a point of nearly minimal
speed, where ordinary weak convergence of the turning measures
would be insufficient.

\paragraph{Strategy for the lower bound.}
The outward normals of an arbitrary staircase determine an
analytic product. Its boundary modulus gives a probability
measure against which we test the normal derivative of the
harmonic extension. The key step is to localize this product
before truncating its Fourier series. The error is controlled
by the excess of the normal derivative over the geometric
lower bound. The resulting polynomials recover the discrete
autocorrelation inequality, with the same $S$ as in the
upper bound. Equality in the limit forces equality in Schwarz's
lemma and identifies the limiting parametrization. Neither bound
requires numerical evaluation of $S$.

\subsection{The profiles used to place the nodes}

We need a regular profile to sample and an estimate in the opposite
direction for arbitrary discrete vectors. The choice of maximizing
profile will have no bearing on the constants.

\begin{lemma}\label{lem:convex-profiles}
For $p=0,2$ there is a nonnegative unit maximizer of $J_p$.
Every such maximizer is strictly positive and smooth on $[0,1]$.
\end{lemma}
\begin{proof}
Taking absolute values can only increase the objective. Pass to
a nonnegative maximizing sequence $f_j$ of unit norm with weak
limit $u$. Since
$J_p(f_j)\le\int_0^1 a_{f_j}(s)\,ds=\|f_j\|_1^2/2$,
we have $\int u>0$. Write $r_j=f_j-u$. Both cross terms in
$a_{f_j}-a_u-a_{r_j}$ tend uniformly to zero by compactness in
$L^2(\mathbb R)$ of the translates of $u$ by distances at most
one. Also $a_{r_j}\rightharpoonup0$ on $[0,1]$. Indeed testing
against any $q\in L^2[0,1]$ gives a quadratic form in $r_j$ with
square-integrable kernel $\mathbf1_{x>y}q(x-y)$, hence a compact
operator. Consequently
\[
 S_p=\lim_j(J_p(u)+J_p(r_j))\le S_p(t^2+(1-t)^2),
 \qquad t=\|u\|_2^2>0.
\]
Thus $t=1$, the convergence is strong and $u$ attains the supremum.

For any nonnegative maximizer the first variation in real directions
of $J_p(u)/\|u\|_2^4$ gives
\[
 S_p u=K*u\quad\text{on }[0,1],\qquad K(s)=|s|^p a_u(s)/2 .
\]
The continuous kernel gives a continuous representative of $u$.
Since $a_u(0)=1$, the kernel is positive at all sufficiently
small nonzero distances. The equation propagates positivity from
any open interval where $u>0$ to its neighborhood, hence to the
entire closed interval.

To justify differentiating, first write $K=B+R$ with $B$ smooth
of compact support and $\|R\|_1<S_p/2$. Let $\omega(h)$ be the
modulus of continuity of $u$ on $[0,1]$. For $x,x+h\in[0,1]$
take the difference on $B$ in the first convolution and on the
zero extension of $u$ in the second. Away from the two endpoint
crossings the latter difference costs at most $\omega(|h|)$.
The crossings occupy length at most $2|h|$. Thus
\[
 S_p\omega(h)\le h\|B'\|_\infty\|u\|_1+
 \|R\|_1\omega(h)+2h\|R\|_\infty\|u\|_\infty\qquad(0<h<1).
\]
It follows that $u$ is Lipschitz on the interval. Integrating
$u(x+s)u(x)$ from zero to $1-s$ shows that $a_u$ is Lipschitz
on $[0,1]$ and vanishes at one. Thus $K$ has integrable weak
derivative on the line. Translation continuity in $L^1$ gives
$u\in C^1[0,1]$, with
\[
 S_p u'(x)=\int_0^x K'(t)u(x-t)\,dt
           -\int_0^{1-x} K'(t)u(x+t)\,dt .
\]
If $u$ is $C^r$ on the closed interval, then so are $a_u$ and
$K$ on the positive lag interval with one-sided derivatives.
The last formula can be differentiated $r$ more times, since
its boundary terms use at most $r-1$ derivatives of $K'$.
This proves the claim by induction.
\end{proof}

Fix such maximizers $w$ for $p=2$ and $u_0$ for $p=0$.

\subsection{Two discrete consequences of the autocorrelation problem}

For a unit vector $v=(v_0,\ldots,v_{n-1})$ extended by zero set
\[
 d_j(v)=\sum_l v_{l+j}\bar v_l,\qquad
 L_n(v)=n^{-3}\sum_{j=1}^{n-1}j^2|d_j(v)|^2 .
\]
\begin{lemma}[Discrete autocorrelation maximum]\label{lem:target-discrete}
One has $\sup_{\|v\|_2=1} L_n(v)=S+O(n^{-1})$.
\end{lemma}
\begin{proof}
Sampling $w$ at cell midpoints and normalizing gives
$S+O(n^{-1})$ by quadrature. Indeed the midpoint rule for
$w(x+j/n)w(x)$ on $[0,1-j/n]$ has error $O(n^{-2})$ uniformly
in $j$. For the reverse bound choose nonnegative maximizing
vectors $v$ by taking absolute values. We show that their
step embeddings $\sqrt n\,v_j$ on $[j/n,(j+1)/n)$ have a
strongly convergent subsequence along every sequence $n\to\infty$.
Along a subsequence take a limit $L\ge S$ of the maxima and a
weak limit $f$ of the embeddings. Then $f\ne0$, since
$L_n(v)\le n^{-1}\sum_{j>0}d_j(v)\le(\sum v_j)^2/(2n)$.
Split the embeddings into the cell averages of $f$ and a
weakly null remainder $z_n$. The mixed correlations at lags
$j/n$ tend uniformly to zero by compactness of the translates
of the zero extension of $f$ over $[-1,1]$. The correlations
of the averages are $a_f(j/n)+o(1)$ uniformly. For continuous
$q$ on $[0,1]$ one has
$n^{-1}\sum_{j>0}q(j/n)a_{z_n}(j/n)\to0$ since the cell
kernels $\mathbf1_{i>l}q((i-l)/n)$ converge in $L^2$ to
$\mathbf1_{x>y}q(x-y)$. Expanding with $q(s)=s^2a_f(s)$
gives $L\le S t^2+L(1-t)^2$ for $t=\|f\|_2^2>0$. Thus $t=1$
and $f$ maximizes $J_2$. In particular the convergence is strong
along this subsequence and $f$ is smooth by Lemma~\ref{lem:convex-profiles}.

The Euler equation is $L_n(v)v=K*v$ on the $n$ indices with
$K_j=j^2d_{|j|}(v)/(2n^3)$ for $|j|<n$, zero elsewhere.
Thus $\|v\|_\infty=O(n^{-1/2})$. The kernel differs by $o(1)$
in $\ell^1$ from the samples $j^2a_f(|j|/n)/(2n^3)$, extended
by zero. These have total variation $O(n^{-1})$. Difference the
convolution on the interior indices, differencing the samples
in the main term and $v$ in the error. Including the two endpoint
jumps of $v$ gives
\[
 (L_n(v)-o(1))\operatorname{TV}(v)
       \le O(n^{-1})\|v\|_1+2\|v\|_\infty=O(n^{-1/2}).
\]
Hence successive correlations differ by $O(n^{-1})$. The
correlation of the embedding linearly interpolates these values,
so its integral objective differs from $L_n(v)$ by $O(n^{-1})$.
This proves the upper bound along the subsequence. If the upper
bound failed, we could start with a sequence along which
$n(L_n(v)-S)$ tends to infinity, a contradiction.
\end{proof}

\begin{lemma}[Circle nodes and their polynomial]\label{lem:target-nodes}
For all sufficiently large $n$, put $N=n-1$. There is a
probability measure $\sum_{j=1}^N\rho_j\delta_{\omega_j}$
on $N$ distinct unit circle points with $\rho_j>0$. It is
symmetric under conjugation, so conjugate points have equal
mass. Its moments $t_r=\sum_j\rho_j\omega_j^{-r}$ satisfy $t_1=0$ and
\[
 \sum_{r=1}^N |t_r/r|^2\le (C_1+o(1))n^{-3},\qquad
 |t_r|\le Cr^2/n^3 \quad(1\le r\le N).
\]
The polynomial $Q_c(z)=\prod_j(1-z/\omega_j)=\sum_{j=0}^N p_j z^j$
has real symmetric coefficients bounded above and below by positive
constants. The sequences $(p_j)$ and $(-nt_j)_{j=1}^N$ have first
and second differences $O(n^{-1})$ and $O(n^{-2})$ on their index
ranges, and $t_N=O(n^{-2})$.
\end{lemma}
\begin{proof}
Take normalized midpoint samples $v$ of $w$ and put
$t_r=-\lambda r^2 d_r(v)/(2n^3 L_n(v))$ for $2\le r\le N$.
Take $t_1=0$, $t_0=1$, and choose $\lambda>0$ so that
$(t_{|i-j|})_{0\le i,j<n}=I-D$ is positive semidefinite and
singular. Indeed at $\lambda=1$ the symmetric nonnegative matrix
$D$ has bounded row sums and Rayleigh quotient $1-O(n^{-3})$
at $v$. Scaling to spectral radius one therefore gives
$c\le\lambda\le1+O(n^{-3})$. The moment bounds follow from
$L_n(v)\to S$ and $\sum |t_r/r|^2\le\lambda^2/(4n^3 L_n(v))$.
The difference estimates for $-nt_r$ follow by differencing
the shifted smooth samples in $d_r$ and the single lost endpoint
product. They hold across zero for the even extension with
diagonal set to zero, since the first few entries are $O(n^{-2})$.

Every entry of $D^2$ lies between $c/n$ and $C/n$ since a fixed
fraction of intermediate indices are at distances between $n/16$
and $15n/16$ from both endpoints and $w$ is strictly positive.
The simple positive Perron vector of mean one is symmetric by
reversal, uniformly bounded above and below by the equation with
$D^2$, and inherits the difference bounds from $D$.
We use the Vandermonde decomposition of a singular positive
semidefinite Toeplitz matrix \cite[Theorem~1]{yangxie2018}.
For the link to the null vector we give the short argument.
Represent $I-D$ by Gram vectors $e_0,\dots,e_N$ in dimension
$N$. Their unique dependence up to scale has the Perron vector
as coefficients. Since both end coefficients are positive,
each of the lists $(e_0,\ldots,e_{N-1})$ and $(e_1,\ldots,e_N)$
is a basis. The shift between them is unitary by equality of
the two Gram matrices. In its spectral resolution the squared
norms of the projections of $e_0$ give the masses. They sum to
$\|e_0\|^2=1$ and give the prescribed moments, which are real.
The first basis makes $e_0$ cyclic, so there are $N$ distinct
eigenvalues, all of positive mass. Projecting the dependence onto
each eigenspace identifies these eigenvalues with the roots of
the Perron polynomial. Its constant coefficient can be normalized
to one, giving $Q_c$. Real coefficients give conjugate roots,
and uniqueness of the masses from the Vandermonde matrix of
moments $0,\ldots,N-1$ gives conjugation symmetry.
\end{proof}

\subsection{An inscribed polygon with a prescribed vertex}

For the upper bound put $n=k+2$ and $N=n-1$. Use the probability
of Lemma~\ref{lem:target-nodes} and define
\[
 R_n(z)=\sum_j\rho_j\frac{\omega_j+z}{\omega_j-z},\qquad
 U=Q_c(R_n+1)/2,\qquad P=Q_c(R_n-1)/(2z^2).
\]
The last expression is a polynomial because $t_1=0$. The kernel
equation for $Q_c$ gives the coefficients of $U$ as
\[
 u_j=p_j+\sum_{r=1}^j t_r p_{j-r}
     =-\sum_{r=1}^{N-j}t_r p_{j+r},\qquad 0\le j\le N.
\]
In particular $u_0=1$, $u_{N-1}=u_N=0$. Reversal gives
$P(z)=-z^{N-2}\overline{U(1/\bar z)}$. The polynomial $U$
has no zeros in the closed disk since $\Re R_n>0$ inside,
$R_n$ is imaginary on the circle away from its poles, and the
simple poles cancel the simple zeros of $Q_c$. Consequently
$P/U$ is a Blaschke product of degree $N-2$. Let $\lambda(t)$
be half its increasing argument at $e^{it}$, starting at $\pi/2$
by symmetry. Its derivative is positive and its increment is
$(N-2)\pi$.

Write $d(t)$ for distance to $2\pi\mathbb Z$. We will use
\begin{equation}\label{eq:target-phase}
 \lambda'(t)=k/2+O(1/d(t)) \qquad(d(t)\ge C/n).
\end{equation}
To prove this, write $b_j=u_j-u_{j-1}$, $1\le j\le N$.
The two zero coefficients at the top remove the boundary term
in $(1-z)U$. For $1\le j\le N$,
\[
 b_j=t_{N-j+1}p_N-\sum_{r=1}^{N-j}t_r(p_{j+r}-p_{j+r-1}).
\]
The lemma gives $\max|b_j|=O(n^{-1})$ since
$\sum|t_r|=O(1)$. Differencing again, the first term changes by
$O(n^{-2})$ and the last summand lost is $O(n^{-2})$.
The remaining sum uses second differences of $p_j$ and is also
$O(n^{-2})$. Thus the total variations with zero extension of
$(b_j)$ and $(j b_j)$ are $O(n^{-1})$ and $O(1)$ respectively.
For $z=e^{it}$ apply $|1-z|\,|\sum a_jz^j|\le\operatorname{TV}(a)$
to both sequences to get
\[
 \begin{aligned}
 (1-z)U(z)&=1+\sum_{j=1}^N b_j z^j=1+O(1/(n d(t))),\\
 \partial_t[(1-z)U(z)]&=i\sum_{j=1}^N j b_j z^j=O(1/d(t)).
 \end{aligned}
\]
Taking $C$ large in \eqref{eq:target-phase} bounds the first
modulus below by $1/2$. Its argument has derivative $O(1/d(t))$.
Since $\partial_t\arg(1-e^{it})=1/2$, the reversal identity
gives $\lambda'=(N-2)/2-\partial_t\arg U(e^{it})=k/2+O(1/d(t))$.

\paragraph{The exceptional arc.}
On the scale $t=x/n$ every subsequence admits a further one
on which $(P/U)(e^{ix/n})$ converges almost everywhere to a
function equal to one only on a null set. Indeed interpolate
$u_j$ at $j/n$ with zero extension to $1$, and take a uniform
limit $u$ with $u(0)=1,u(1)=0$. Then $U(e^{ix/n})/n\to
V(x)=\int_0^1u(s)e^{ixs}\,ds$. The limiting quotient off the
isolated zeros is $-e^{ix}\overline{V(x)}/V(x)$. Constancy on
an interval would imply by analyticity and Fourier uniqueness
that $u$ is a scalar multiple of its reflected conjugate.

\begin{lemma}[Prescribing a vertex by varying the turns]\label{lem:target-inscribed}
Fix any $v_*\in\partial\Omega$. There exist ordered nodes
$\tau_j=e^{i\theta_j}$ and turns $0\le q_j<\pi$ of sum $2\pi$
with
\[
 \lambda(\theta_1)=\pi,\qquad
 \lambda(\theta_{j+1})-\lambda(\theta_j)=\pi-q_j,\qquad
 \theta_{N+1}=\theta_1+2\pi
\]
such that, for $Q_q(z)=\prod_j(1-z/\tau_j)$ and some scalar
$C_n\ne0$, the jumps
\[
 J_j=C_n P(\tau_j)/Q_q'(\tau_j)
\]
give a mean-zero staircase $f_n$ taking consecutive values
$v_j\in\partial\Omega$ in clockwise order on
$[\theta_j,\theta_{j+1})$, with $v_N=v_*$.
\end{lemma}
\begin{proof}
\emph{Step 1. Construct a centered polygon for each turn vector.}
Read indices cyclically. Since $\lambda$ increases strictly and
$\sum_j(\pi-q_j)=(N-2)\pi$ is exactly its increment,
the phase conditions give distinct nodes in order on one turn.
Start with $C_n=1$. The jumps sum to zero by the degree
difference of two in the partial fraction expansion of $C_nP/Q_q$.
The reversal formula gives
$\arg P(\tau_j)=(N-2)\theta_j/2+\lambda(\theta_j)+\mathrm{const}$.
Factoring the node differences into sines gives
$\arg Q_q'(\tau_j)=(N-2)\theta_j/2+j\pi+\mathrm{const}$
modulo $2\pi$. Thus the turn from $J_j$ to $J_{j+1}$ is $q_j$
clockwise. To see convexity, start at a given edge and project
all the following edges on its outward normal. The projections
are first nonpositive and then nonnegative by the order of the
directions. They sum to zero, so every vertex is on the inner
side of the edge line or on the line itself. The directions
span the plane since the turns sum to $2\pi$ and each is below
$\pi$. This gives a convex polygon traversed once, allowing
collinear consecutive edges.
Translate the vertices after the jumps to satisfy
$\sum_j(\theta_{j+1}-\theta_j)v_j=0$. The origin is interior
by positivity of the weights. Rotate so $v_N$ lies on the ray
of $v_*$. All choices depend continuously on the turns.

\emph{Step 2. Encode inscription by a vector field.}
First assume that $\Omega$ is strictly convex.
Use the gauge $\gamma(v)=\inf\{r>0:v\in r\overline\Omega\}$.
Put $H_j=\gamma(v_j)^2$, $l_j=|J_j|$ and consider the field
\[
 V_j=\frac{H_{j+1}-H_j}{l_{j+1}}-
     \frac{H_j-H_{j-1}}{l_j}.
\]
Its components sum to zero. At a zero all the slopes coincide,
hence vanish by summation of the differences. If $q_j=0$,
the intermediate vertex lies strictly between its two neighbors,
so $V_j>0$. Indeed the squared gauge is strictly convex. For
unequal gauges this follows from convexity of the gauge and
strict convexity of squaring on the nonnegative axis, and for
equal positive gauges it follows from strict convexity of the
body.

Write $\bar q=2\pi/N<\pi$. In the affine hyperplane of the
turns take the straight homotopy from $V$ to the field
$(\bar q-q_j)_j$, on the polytope cut out by
$0\le q_j\le\pi-\epsilon$. Both fields point strictly inward
in coordinate $j$ on a lower face. We show that for all small
$\epsilon>0$ no homotopy zero lies on any upper face.

\emph{Step 3. Bound sums of jumps at a collision.}
Suppose to the contrary that there are homotopy zeros
along upper faces with $\epsilon\downarrow0$. Pass to
limiting turns and nodes. Put $a_j=(\theta_{j+1}-\theta_j)/(2\pi)$.
Since $\lambda'$ is continuous and strictly positive for fixed
$n$, the gaps that collapse are exactly those with $q_j\to\pi$.
There is at least one such gap. At a node of a colliding pair
$|Q_q'(\tau_j)|\to0$, whereas $P$ has no circle zeros. Thus
$|J_j|\to\infty$ and $B=\max_j\gamma(v_j)\to\infty$ since
the gauge is comparable to Euclidean length. Pass to limits
for all $v_j/B$.
Call a vertex exterior if its gap has positive limiting length.
There is at least one such vertex since $\sum a_j=1$.
Two exterior vertices differ by a bounded amount before
division by $B$. In fact their difference
is a sum over complete clusters of coinciding limiting nodes,
including singletons. The sum of the jumps of each cluster is
the integral of $C_nP(z)/Q_q(z)$ divided by $2\pi i$ around a fixed
small surrounding circle separating it from all other clusters.
Here $|C_n|=1$ and the denominators stay bounded away from zero. This also
treats a cluster crossing the seam. Thus all exterior vertices
have the same normalized limit, which is zero by
$\sum_j a_j v_j/B=0$.

This argument used only the collision, so it excludes equal
gauges along any sequence approaching a collision.
The exclusion holds even for varying gauges with common
comparison constants, since then the normalized exterior
vertices still tend to zero while the maximum normalized gauge
is one.

\emph{Step 4. Sum the field over a block of large vertices.}
The limiting values of $H_j/B^2$ have maximum one. Choose a
maximal cyclic block $p,\ldots,r$ on which they equal one.
The block is proper, and every $q_j$ in it tends to $\pi$.
Summation gives
\[
 \frac1B\sum_{j=p}^r V_j
 =\frac{H_{r+1}/B^2-H_r/B^2}{l_{r+1}/B}
  -\frac{H_p/B^2-H_{p-1}/B^2}{l_p/B}.
\]
Both denominators have positive finite limits because the two
normalized endpoint pairs have distinct limiting gauges.
The expression therefore has strictly negative limit.
The sum of $\bar q-q_j$ over this block is also strictly
negative eventually. No convex combination can vanish, proving
the assertion on upper faces.

For small $\epsilon$ the constant vector of turns $\bar q$
is interior. After translation to the sum-zero hyperplane the
comparison field is minus the identity, of nonzero Brouwer
degree. Homotopy invariance gives a zero of $V$, so all gauges agree.

\emph{Step 5. Admit flat sides.}
Apply the construction to $\gamma+\eta|\cdot|$ for $0<\eta<1$.
These gauges have strictly convex unit balls. Their comparison
constants with Euclidean length are uniform, so Step 3 bounds
the turns away from $\pi$ along a subsequence as $\eta\downarrow0$.
The vertices depend continuously on the turns there. Thus the
limiting vertices have equal $\gamma$-values, allowing zero turns.
Divide by that common positive value, incorporating both the
rotation and this dilation into $C_n$. The chosen ray fixes
$v_N=v_*$. Radial order about zero is boundary order for both
the polygon and the target. In particular consecutive points
are distinct even on a flat side.
\end{proof}

\subsection{The quotient of the node polynomials}

Define $A_n(\theta_1)=0$, giving $A_n$ jumps $q_j$ at the
midpoints of $[\theta_j,\theta_{j+1}]$ and extending with
increment $2\pi$. Put
\[
 D_n=Q_c/Q_q,\qquad
 B_n(z)=\exp\left(-\frac1\pi\int\log(1-ze^{-it})\,dA_n(t)\right),
\]
with logarithm zero at zero. Then
\begin{equation}\label{eq:target-quotient}
 |D_n|\le C|B_n|\quad (|z|\le e^{-1/n}),\qquad
 D_n/B_n\to1\quad\text{locally in }\mathbb D .
\end{equation}
If $A_n$ tends uniformly to zero on every signed arc
$|t|\le M/n$ for fixed $M$, then
\begin{equation}\label{eq:target-scaled}
     D_n(z)/B_n(z)\to1,\qquad z=e^{(-a+ix)/n}
                  \quad(a\ge1,\ x\in\R\text{ fixed}).
\end{equation}
To prove these estimates, the circle nodes are exactly the integer
crossings of $(\lambda+t)/\pi$ since
$z^2P/U=(R_n-1)/(R_n+1)$ equals one precisely at the poles of
$R_n$. The new nodes are the crossings of $(\lambda+A_n)/\pi$.
Indeed $\lambda(\theta_j)+A_n(\theta_j)=j\pi$, and the midpoint
jump goes from a value strictly above $j\pi$ to one strictly
below $(j+1)\pi$. Each floor increases by $N$ in one turn, so
their difference is periodic. The Stieltjes derivative of the
difference is the signed count of the two sets of nodes.
Integrating by parts, with
$K_z(t)=\partial_t\log(1-ze^{-it})$ and braces denoting
fractional parts, gives
\[
 \log(D_n/B_n)=\int_0^{2\pi}K_z(t)
 \left[\left\{\frac{\lambda+t}{\pi}\right\}
       -\left\{\frac{\lambda+A_n}{\pi}\right\}\right]dt .
\]
Indeed the term $(A_n-t)/\pi$ gives $\log B_n$ since the mean
of the logarithm vanishes.

Outside $d(t)<M/n$ for large $M$, either argument $s$ of a
fractional part satisfies, off the jumps,
\[
 \{s\}-1/2=(2\pi/k)\partial_t L(s)+O(1/(n d(t)))
\]
by \eqref{eq:target-phase}, where $L$ is a periodic Lipschitz
primitive of $\{s\}-1/2$. Its jumps after composition have
total size $O(\sum q_j)=O(1)$. For $z=r e^{i\theta}$,
$|K_z|\le C/(1-r+d(t-\theta))$ and
$|K_z'|\le C/(1-r+d(t-\theta))^2$. Integration by parts thus
costs $O(1/(n(1-r)))$ including the jumps. Cauchy--Schwarz
bounds the error by $C/\sqrt{Mn(1-r)}$ and the central arc
costs $O(M/(n(1-r)))$. Fixed $M$ proves \eqref{eq:target-quotient}.
For \eqref{eq:target-scaled} choose $M>2|x|+C$. The outer
costs are $O(1/M)$ using $|K_z|\le C/d(t)$ and
$|K_z'|\le C/d(t)^2$. On the central arc in variable $nt$
the two fractional parts differ by $o(1)$ almost everywhere
on a further subsequence by the local phase limit after
\eqref{eq:target-phase}, which excludes integer levels almost
everywhere. Use boundedness of $K_z/n$ and then let $M$ grow.

\paragraph{The limiting parametrization.}
Outside the arc $d(t)\le C/n$, enlarge $C$ in
\eqref{eq:target-phase} to ensure $\lambda'\ge k/4$. Each
gap uses at most $\pi$ of phase, so its length is at most
$2C/n+4\pi/k$. Likewise $\theta_1=O(n^{-1})$, since
$\lambda(0)=\pi/2$. The staircase variation is at most
the target perimeter. The identity
\begin{equation}\label{eq:target-residue}
 \int\frac{df_n(t)}{z-e^{it}}
       =C_n\frac{R_n(z)-1}{2z^2}D_n(z)
\end{equation}
gives $|C_n|=2\pi|c_{-1}(f_n)|$ by comparison at infinity,
since the leading coefficients of both node polynomials have
modulus one. Thus $C_n$ stays bounded. By Helly selection of
the clockwise lifts we have subsequential almost everywhere
and $L^1$ convergence to a function $f$ of bounded variation.
The right side of \eqref{eq:target-residue} tends locally to
zero inside the disk by the fixed moments in
Lemma~\ref{lem:target-nodes} and \eqref{eq:target-quotient},
using removability at zero. The interior expansion of the left
side is $-2\pi i\sum_{j\ge1}j c_j(f_n)z^{j-1}$. Hence $f$ has
only strictly negative frequencies by centering.

The limit has a continuous representative. Indeed $\bar f$ is
the boundary function of a bounded analytic function, so the
conjugate Poisson integrals of both components stay bounded.
A jump in one component contradicts this. Pairing both sides
of the jump at distance $s$, the component difference has fixed
sign and is bounded away from zero for all sufficiently small
$s$. The conjugate kernel is comparable to $1/s$ on
$1-r<s<c$ and bounded outside that fixed neighborhood, giving
logarithmic divergence. Now $f$ takes boundary values and is
nonconstant by its zero mean. A jump of a limiting clockwise
lift would have to traverse a whole turn, forcing constancy
elsewhere. Thus the lifts converge uniformly along this subsequence
by monotonicity and the limit has degree $-1$. Its anti-analytic
extension maps into $\Omega$ by the supporting half-planes.
Composing with $F^{-1}$ and conjugating gives a continuous inner
function of degree one fixing zero, hence a rotation by the
argument principle. Rotate the input of $F$ to make $F(1)=v_*$.
The marked vertex $f_n(\theta_1-)=v_*$ then fixes the limit on
every subsequence as
\[
 f(t)=\overline{G(e^{it})},\qquad G(z)=\overline{F(\bar z)} .
\]

The positive measures $dA_n$ converge weakly to the clockwise
turning measure $dA$ of this parametrization. At a point with
unique tangent the directions of neighboring chords converge
to that tangent by convexity and uniform convergence. Thus on
arcs with regular endpoints the sums of turns converge to the
changes of tangent. For the lift of the directions one can
subdivide into finitely many arcs of turn less than $\pi$
with regular endpoints, using the cone of their one-sided
tangents for all internal chords. This is possible since every
turn atom is strictly less than $\pi$ by the interior disk.
Consequently $D_n$ has local limit
\[
 B(z)=\exp\left(-\frac1\pi\int\log(1-ze^{-it})\,dA(t)\right).
\]
In the exterior $D_n(z)=\gamma_n\overline{D_n(1/\bar z)}$
with $|\gamma_n|=1$ and $R_n(z)=-\overline{R_n(1/\bar z)}\to-1$.
The exterior limit of the left side in \eqref{eq:target-residue}
is $-2\pi i z^{-2}\overline{G'(1/\bar z)}$ by the negative
Fourier coefficients. Comparing first the coefficient at
$z^{-2}$ and then the full limits gives
\begin{equation}\label{eq:target-turn}
 G'(z)=G'(0)B(z),\qquad |C_n|\longrightarrow2\pi|G'(0)|.
\end{equation}

\paragraph{A regular point at nearly minimal speed.}
The real part of $\log B$ is the Poisson extension of the
integrable boundary logarithmic potential by Fubini, and it
is bounded below by $-2\log 2$. The derivative $G'$ has
radial limits almost everywhere and the boundary speed is
$|G'|$. For detail, cover the circle by finitely many arcs
whose slightly larger arcs have turn masses less than $\pi$.
On each arc the distant factors are bounded. For local mass
$m_0>0$, Jensen bounds $|B|^p$ by a constant times the average
of $|1-ze^{-it}|^{-pm_0/\pi}$ against the normalized local
measure. Choose $p>1$ close enough to one that all exponents
are below one. This gives a uniform angular $L^p$ bound.
Weak compactness and the Poisson formula yield an $L^p$
boundary function with almost everywhere radial convergence
and strong $L^1$ convergence. Integrating the angular derivatives
on inner circles proves absolute continuity and the speed claim.
In particular $|G'|\ge b>0$ throughout the disk by the Poisson
formula for the logarithm. The inverse map of $F$ is
$1/b$-Lipschitz by integration on segments in the convex target.

So far the marked vertex was arbitrary. Changing it only
rotates the input of $F$, so the essential infimum of the speed
is unchanged. For any $\epsilon>0$ the angles with radial speed
at most $b+\epsilon$ have positive measure. Choose one whose
image $v_*$ has turn mass at most $Cs$ in each arclength
neighborhood of radius $s$ for all small $s$. This is possible
by differentiation of finite measures in arclength and the bound
$ds=|F'(e^{it})|\,dt\ge b\,dt$.

Repeat the construction at this point. Since $\theta_1=O(1/n)$
and $A_n(\theta_1)=0$, the supremum of $|A_n|$ on $|t|\le M/n$
is bounded by the mass of $dA_n$ on $|t|\le(M+C)/n$.
This tends to zero by weak convergence since $dA$ has no
atom at zero. Thus \eqref{eq:target-scaled} applies.

\paragraph{Control of logarithmic concentration.}
Weak convergence alone would not justify evaluation of the
logarithmic potential on the shrinking scale. A small amount
of turn very close to zero can be magnified by the logarithm.
We first control how much of the target the trial visits over
a short source interval. We then use the regularity of the
marked point to bound the turn. The resulting estimate is
\begin{equation}\label{eq:target-small-turn}
 dA_n([-s,s])\le C s^{1/2}\qquad (1/n\le s\le s_0).
\end{equation}

\emph{Resolvent bounds.}
Take an arc centered at zero with regular endpoints and
$dA$-mass below $\pi/4$. By weak convergence its $dA_n$-mass
is also below $\pi/4$ for large $n$. At $r=e^{-s}$, the
logarithm in $B_n(r)$ has bounded real part off this arc and
$\log(1/|1-re^{-it}|)\le \log(1/s)+O(1)$ inside it.
Thus \eqref{eq:target-quotient} and reflection give
$|D_n(r)|+|D_n(1/r)|\le C s^{-1/4}$.

For the circle probability $\nu_n$ of Lemma~\ref{lem:target-nodes}
use the Fej\'er kernel $K_n(t)=n^{-1}|\sum_{j=0}^{n-1}e^{ijt}|^2$.
Its convolution with $\nu_n$ is bounded by
$1+2\sum_{j=1}^N |t_j|=O(1)$, while $K_n\ge cn$ for
$|t|\le1/n$. Covering by arcs of this radius gives
$\nu_n(I)\le C(|I|+1/n)$ for every angular interval $I$.
The kernel in $R_n(r)$ is bounded by $C/(s+d(t))$.
The arc $d(t)\le s$ and each successive dyadic shell therefore
contribute $O(1)$, using $s\ge1/n$. Together with reflection,
this gives $|R_n(r)|+|R_n(1/r)|\le C(1+|\log s|)$.

\emph{From the resolvent to variation.}
If $\mathcal C$ denotes the left side of \eqref{eq:target-residue},
then
\[
 \int\frac{1-r^2}{|e^{it}-r|^2}\,df_n(t)
 =r^{-1}\mathcal C(1/r)-r\mathcal C(r).
\]
Indeed the kernel on the right is
$1/(1-re^{it})+r/(e^{it}-r)$.
The two bounds just proved and \eqref{eq:target-residue} bound
the modulus of this integral by $Cs^{-1/4}(1+|\log s|)$.
To prevent cancellation, project on the clockwise unit tangent
at $v_*$. Regularity at $v_*$ gives a small boundary arc where
all clockwise one-sided unit tangents have projection at least
$1/2$. By uniform convergence of the lifted parametrizations,
all chords on some fixed source arc about zero lie in this
cone of directions. On the complement the Poisson kernel is
$O(s)$ and total variation is bounded by the perimeter.
Since the kernel is at least $c/s$ on $[-s,s]$, this gives
\[
  |df_n|([-s,s])\le C s^{3/4}(1+|\log s|)\le C'\sqrt{s}.
\]

\emph{From variation to turn.}
Enlarge the radius to $s+C/n$ so that the block of chords
contains the marked vertex and both chords of every turn whose
midpoint lies in $[-s,s]$. This uses the mesh estimate and
costs a bounded factor since $s\ge 1/n$. Decrease $s_0$ so the
whole block stays in the tangent cone just used. The arclength
between successive vertices is at most twice the chord length,
by integrating the tangent projection. Hence all the intervening
arcs lie within arclength $C\sqrt{s}$ of $v_*$. Chord directions
lie between the extreme one-sided tangent directions of these
arcs. The turns telescope, so their sum is bounded by the full
turn of that one boundary neighborhood. The choice of $v_*$
now gives \eqref{eq:target-small-turn}.

At $z=e^{(-a+ix)/n}$ as in \eqref{eq:target-scaled} the
logarithmic kernels are now uniformly integrable near zero in
the limit. On $|t|\le C_{a,x}/n$ the cost is $O(n^{-1/2}\log n)$,
and farther away sum $O(s^{1/2}(1+|\log s|))$ on dyadic shells
of radius $s$. Imaginary parts stay bounded. Thus $B_n(z)\to B(1)$
and $D_n(z)\to B(1)$, with the radial value given by the same
domination.

\paragraph{Recovering the projected primitive.}
In \eqref{eq:target-residue} replace $(R_n-1)/2$ by
$T(z)=\sum_{r=2}^N t_r z^r$ without changing coefficients
through degree $k-1$ after division by $z^2$. The zero-extended
coefficients of $T$ have second differences of $\ell^1$ norm
$O(n^{-2})$ by Lemma~\ref{lem:target-nodes}, including both ends.
Hence $|T(z)|\le C\min(1,(n|1-z|)^{-2})$ in the disk, and
$T(z)/z^2=O(n^{-2})$ on $|z|\le1/2$ by the maximum principle.
With planar area $dA_{\rm pl}$ we obtain
\[
 \int_{|z|\le e^{-1/n}}
 \left|\frac{T(z)}{z^2}\right|^2|D_n(z)-B(1)|^2
          \log(1/|z|)\,dA_{\rm pl}(z)=o(n^{-3}).
\]
Indeed away from a fixed neighborhood of one this is $O(n^{-4})$.
The preceding finite-arc Jensen estimate applies uniformly to
$B_n$ with exponent two in area, since the larger arcs may
have continuity endpoints and masses uniformly below $\pi$,
and the local powers below two are area integrable.
Near one put $\rho=|1-z|$, $r=|z|$. In $\log |B_n|$ the part
$|t|\ge4\rho$ is bounded above by dyadic summation using
\eqref{eq:target-small-turn}. The remaining arc has mass at
most $C\sqrt\rho$ since $4\rho\ge1/n$, and at most $\pi/4$
after shrinking the neighborhood. There use
$\log(1/|1-ze^{-it}|)\le\log(1/\rho)+\log(\rho/(1-r))$.
Thus $|D_n(z)|^2\le C(\rho/(1-r))^{1/2}$. Under
$z=e^{(-a+ix)/n}$ the integrand including Jacobian, multiplied
by $n^3$, is bounded by
\[
 C\,\frac{a}{(a^2+x^2)^2}
       \left(\frac{\sqrt{a^2+x^2}}{a}\right)^{1/2},\qquad a\ge1 .
\]
This is integrable and the scaled quotient limit gives pointwise
convergence to zero.

For a series $\sum_{j\ge1}v_j z^{j-1}$ the same weighted
area norm squared bounds $c\sum_{j=1}^k|v_j|^2/j^2$ below
by orthogonality, since the radial integrals are
$e^{-2j/n}(1+2j/n)/(4j^2)$. Consequently, by centering,
\[
 \sqrt{E_k(f_n)}
 \le\frac{|C_n|}{2\pi}|B(1)|
       \left(\sum_{j=1}^k|t_{j+1}/j|^2\right)^{1/2}
       +o(n^{-3/2}).
\]
Shifting the denominator from $j+1$ to $j$ costs $O(n^{-4})$
in the sum of squares by the moment bound. By
\eqref{eq:target-turn} this proves
$\limsup k^3 E_k(f_n)\le C_1(b+\epsilon)^2$.
Letting $\epsilon$ decrease to zero proves the upper bound.

\subsection{Pressure of the supporting lines}

For the lower bound in Theorem~\ref{thm:convex-targets} use
$N=k+1$. Work first with finite staircases sampled at points
of unique outward normal $u(t)$, with induced forward increments
of the normal lift below $2\pi$. This suffices at fixed degree.
Indeed first approximate the lift by smooth strictly increasing
lifts and then sample on fine partitions at regular values.
These are dense, and the maximum turn on shrinking boundary arcs
has limsup at most the largest atom of the turn measure, below
$\pi$. The lift of the normal accumulates $k$ turns.
An increment can vanish along a flat side.

Write $J_v(X)=\sup_{Y\in\Omega}\Re(\bar v(Y-X))$ for the
support gap in unit direction $v$. Let $Y=H+\bar G$ be the
Poisson extension of $g$ with $H,G$ analytic and $G(0)=0$.
On the open plateaus put
\[
 W(t)=\int\frac{J_{u(t)}(g(s))}{1-\cos(s-t)}\,dm(s)
      =\Re(\overline{u(t)}\partial_rY(e^{it})).
\]
The second formula follows by differentiating the Poisson kernel.
Comparison with the same kernel at radius $r<1$ gives
\begin{equation}\label{eq:target-poisson}
 W(t)\ge\frac{2r}{1-r^2}J_{u(t)}(Y(re^{it})).
\end{equation}

\begin{lemma}[Pressure of a staircase]\label{lem:target-pressure}
Let the positive normal jumps have fractions $d_j$ of a full
turn at $z_j$, so $0<d_j<1$, $\sum d_j=k$. Put
\[
 \Psi(z)=c\prod_j(1-z/z_j)^{d_j},\qquad \|\Psi\|_2=1,\qquad
 d\mu=|\Psi|^2dm .
\]
With the analytic powers equal to one at zero, choose the phase
of $c$ so $u\Psi=z^k\bar \Psi$ on the circle. Then
\begin{equation}\label{eq:target-product}
 I=\int W\,d\mu\le2\Re\sum_{j=1}^k j c_j(g)(\Psi^2)_{k-j}.
\end{equation}
\end{lemma}
\begin{proof}
The phase choice follows because $z^k\bar \Psi/\Psi$ is constant
between jumps and has forward jumps $2\pi d_j$ modulo $2\pi$,
by the arguments of the factors. On each plateau the tangential
derivative vanishes, giving $W=2\Re(\bar u zH')$. The right
side of \eqref{eq:target-product} is twice the real part of
coefficient $k$ of $\Psi^2zH'$. Use
\[
 zH'(z)=\frac{1}{2\pi i}\int \frac{z}{e^{it}-z}\,dg(t)
\]
and take radial limits in the coefficient integral. At a positive
normal jump the product is $O_g(1+|z-z_j|^{2d_j-1})$ and has
an integrable radial majorant. At a jump with unchanged normal
$u_0$ the displacement is $iu_0 l$ for $l>0$ along a flat side.
Freeze $z^{-k}\Psi^2$ at that jump $z_0$ at its value
$\bar u_0 |\Psi(z_0)|^2$. The difference cancels the simple pole.
Twice the real part of the frozen term is $l|\Psi(z_0)|^2/(2\pi)$
times the Poisson kernel centered at $z_0$ minus that same
constant. Thus only nonnegative atoms are added to the integrated
plateau formula. Explicitly, with $l_j$ the lengths of those
flat-side jumps,
\[
 2\Re \sum_{j=1}^k j c_j(g)(\Psi^2)_{k-j}
  =I+\frac1{2\pi}\sum_{\text{unchanged normal at }z_j}
       l_j|\Psi(z_j)|^2 .
\]
\end{proof}

\paragraph{The disk comparison.}
Assume $N^3 E_k(g)\le A_0$, so $I=O(1)$ by
\eqref{eq:target-product}, Cauchy--Schwarz and $|(\Psi^2)_j|\le1$.
Set
\[
 \epsilon=(\log N/N)^{1/3},\quad h=\epsilon^2,\quad
 R=1-3\log N/N,\quad r=1-h .
\]
Take $N$ sufficiently large. For $|z|\le R$ split the series of
$H$ at $N$. Cauchy--Schwarz on the two parts gives
\[
 |H(z)|\le\sqrt{N E_k(g)}
       +\|g\|_2 R^N/\sqrt{1-R^2}\le C/N.
\]
The Poisson extension $Y$ takes values in $\overline\Omega$.
Choose $L=1+O(1/N)$ with $(L-1)d_\Omega>C/N$. Then
$\overline{G(Rz)}/L$ is the convex combination with weights
$1/L$ and $1-1/L$ of $Y(Rz)$ and $-H(Rz)/(L-1)$.
The second point lies inside the disk of radius $d_\Omega$ about
zero, so the combination belongs to $\Omega$ for $|z|\le1$.
Define
\[
 \chi(z)=\overline{F^{-1}(\overline{G(Rz)}/L)},\qquad
 a=|\chi'(0)|=\frac{R|c_{-1}(g)|}{L|F'(0)|}\le1 .
\]
The disk map $\chi$ fixes zero and satisfies
$Y(Rz)=F(\overline{\chi(z)})+O(1/N)$. Put $Z_t=\overline{\chi(re^{it}/R)}$,
$X_t=F(Z_t)$ and $b_a=2b/(1+a)$. Schwarz--Pick applied to
$\chi(z)/z$ gives $|Z_t|\le x(x+a)/(1+ax)$ for $x=r/R$, also
in the rotation case. In particular
\[
 b(1-|Z_t|)\ge b\frac{(1-x)(1+x)}{1+ax}
   \ge h(b_a-C\epsilon),
\]
since $(1-R)/h=3\epsilon$. The inverse Lipschitz bound gives
$\operatorname{dist}(X_t,\partial\Omega)\ge b(1-|Z_t|)$.
To bound the support gaps above, first replace $X_t$ by
$Y(re^{it})$ at cost $O(1/N)$. Each gap at this latter point
is a Poisson average of the nonnegative boundary gaps. If
$d(t-s)\le2h$, the two Poisson kernels at $re^{it}$ and
$re^{is}$ have ratio between $1/9$ and $9$, by the triangle
inequality and $1-r=h$. Thus \eqref{eq:target-poisson} gives
\begin{align*}
 b(1-|Z_t|)&\le\operatorname{dist}(X_t,\partial\Omega)
       \le J_{u(t)}(X_t)\le h(1+Ch)W(t)+C/N,\\
 J_{u(s)}(X_t)&\le Ch(1+W(s))\qquad (d(t-s)\le2h).
\end{align*}
In particular $E(t)=W(t)-b_a+C_0\epsilon\ge0$ on plateau
interiors for a fixed $C_0$.

\begin{lemma}[Variation of the supporting normal]\label{lem:target-local-turn}
For any $\lambda>0$ and $d(s-t)\le2h$ one has on plateau interiors
\[
 |u(t)-u(s)|\le \lambda E(t)
             +C_\lambda\sqrt{h(1+W(t)+W(s))}.
\]
\end{lemma}
\begin{proof}
Denote the square root by $\ell$. Fix a large constant $K$
to be chosen at the end. When $K\ell\ge1/2$ use
$|u(t)-u(s)|\le2\le4K\ell$, so assume $K\ell<1/2$.
The constants below are independent of $K$ except where indicated.

\emph{Step 1. Compare both normals with one short boundary arc.}
Let $p$ be a nearest boundary point to $X_t$. The support
estimates give $D=|X_t-p|\le C\ell^2$. Write $\omega$ for the
total turn on the closed arc extending arclength $\ell$ each
way from $p$, including endpoint atoms. We claim
\[
 |u(t)-u(s)|\le C(\omega+\ell).
\]
It suffices to consider small $\omega+\ell$. Take a
counterclockwise unit tangent $T$ at a regular point of the arc
and its outward normal $v_0$. The two endpoints are
$p\pm\ell T+O(\ell\omega)$ by integration of the unit tangent.
For either $v=u(t),u(s)$,
$J_v(p)\le J_v(X_t)+D\le C\ell^2$. Testing the two endpoints
in the supremum defining $J_v(p)$ gives
$\pm\ell\Re(\bar v T)\le C(\ell^2+\ell\omega)$.
Hence $v$ is within $C(\ell+\omega)$ of one of $v_0,-v_0$.
To choose the sign, the disk about zero gives
\[
 \Re(\bar v p)\ge d_\Omega-C\ell^2,\qquad
 \Re(\bar v_0 p)\ge d_\Omega-\ell .
\]
The second estimate uses the point where $v_0$ is a normal.
Since $|p|$ is bounded, $v$ must be close to $v_0$.
This proves the claim without any smoothness assumption at $p$.

\emph{Step 2. Bound the turn by the increase of conformal speed.}
By reflection of \eqref{eq:target-turn}, with $\kappa$ the
turning measure of $F$ in positive orientation on the source
circle,
\[
 \log|F'(z)|=\log|F'(0)|-\frac1\pi
         \int\log|\zeta-z|\,d\kappa(\zeta),\qquad
 \kappa(\partial\mathbb D)=2\pi .
\]
Take $z$ on the curve $F^{-1}([X_t,p))$ and set $r_0=1-K\ell$.
For $\zeta$ in the inverse image of the chosen boundary arc,
the inverse Lipschitz estimate gives
$|\zeta-z|\le(\ell+D)/b\le C'\ell$, whereas
$|\zeta-r_0 z|\ge K\ell$. For all $|\zeta|=1$ the identity
\[
 |\zeta-r_0 z|^2=r_0|\zeta-z|^2+(1-r_0)(1-r_0|z|^2)
\]
gives $|\zeta-r_0z|\ge r_0|\zeta-z|$. The arc has $\kappa$-mass
$\omega$, so subtracting the logarithmic formulas yields
\[
 \log\frac{|F'(z)|}{|F'(r_0 z)|}
 \ge \frac{\omega}{\pi}\log(K/C')+2\log r_0 .
\]
Here the negative logarithm of $r_0$ costs at most twice its
absolute value. Use $|F'(r_0z)|\ge b$ and integrate along the
inverse curve, first stopping short of $p$. The curve starts at
$Z_t$ and ends on the circle, so its length is at least $1-|Z_t|$.
Its image has length $D$. Consequently
\[
 (1-K\ell)^2(K/C')^{\omega/\pi}
 \le\frac{D}{b(1-|Z_t|)}
 \le\frac{(1+Ch)W(t)+C/(Nh)}{b_a-C\epsilon}
 \le 1+C(E(t)+\epsilon).
\]
The last step uses $b_a\ge b$, $W(t)\le E(t)+b_a$ and
$1/(Nh)=O(\epsilon)$. Taking logarithms and using
$-\log(1-K\ell)\le2K\ell$ and $\epsilon\le\ell$ gives
\[
 \omega \log(K/C')\le C E(t)+(C+4\pi K)\ell .
\]
Since $C$ and the constant in Step 1 are independent of $K$,
we can first choose $K$ to make the coefficient of $E(t)$
in the combined bound at most $\lambda$, then absorb the
remaining coefficient into $C_\lambda$.
\end{proof}

\paragraph{Localization before truncation.}
Choose a polynomial $H_0$ of Hardy norm one and degree
$m=O(\log N/h)$ with $\int_{|t|>h}|H_0(e^{it})|^2\,dm(t)\le N^{-4}$.
For instance normalize $(\sum_{j=0}^{L_0-1}z^j/L_0)^p$ with
$L_0=\lceil20/h\rceil$, $p=\lceil5\log N\rceil$. The base has
modulus at least $2/\pi$ on $|t|\le1/L_0$ and at most
$\pi/(L_0 h)$ outside $[-h,h]$. Put
\[
 \Psi_y(z)=H_0(e^{-iy}z)\Psi(z),\quad d\mu_y=|\Psi_y|^2dm,\quad
 M_y=\int d\mu_y,\qquad e_y=\inf_{|v|=1}\|(u-v)\Psi_y\|_2 .
\]
Averaging $\mu_y$ in $y$ recovers $\mu$. We claim
\begin{equation}\label{eq:target-average}
 \int\sqrt{M_y}e_y\,dm(y)\le\lambda\int E\,d\mu+C_\lambda\epsilon .
\end{equation}
Split $\mu_y$ into the part on $d(s-y)\le h$ of mass $M_y^0$
and the rest of mass $M_y^1$. Choose a plateau point $t$ in
the first arc with pressure arbitrarily close to its infimum
there and take $v=u(t)$. In Lemma~\ref{lem:target-local-turn}
we may then use $W(t)\le W(s)+o(1)$ throughout that arc.
By the triangle inequality and passage to the infimum,
\[
 e_y\le\min(2,\lambda E_{\min})\sqrt{M_y^0}
    +C_\lambda\left(h\int(1+W)\,d\mu_y\right)^{1/2}
    +2\sqrt{M_y^1},
\]
where $E_{\min}$ is the infimum there. Multiply by $\sqrt{M_y}$.
The first term contributes at most $\lambda\int E\,d\mu_y+
2\sqrt{M_y M_y^1}$. Integrate and use Cauchy--Schwarz,
$\int M_y\,dm(y)=1$, $\int M_y^1\,dm(y)\le N^{-4}$ and $I=O(1)$
to obtain \eqref{eq:target-average}.

Since $u\Psi=z^k\bar \Psi$, the function $u\Psi_y$ has no frequencies
above $k+m$. Thus for $V_y$ the truncation of $\Psi_y$ at $k+m$
we have $\|\Psi_y-V_y\|_2\le e_y$. For a minimizing unit scalar $v$,
\[
 \|u|\Psi_y|^2-v|V_y|^2\|_1\le 3\sqrt{M_y}\,e_y .
\]
Write $\mathcal L(f)=(j c_j(f))_{1\le j\le k}$. By
Lemma~\ref{lem:target-discrete},
$\|\mathcal L(|V_y|^2)\|_2\le(N+m)^{3/2}(\sqrt S+O(N^{-1}))M_y$,
and $\|\mathcal L(f)\|_2\le C N^{3/2}\|f\|_1$. Averaging and
using \eqref{eq:target-average} and $m/N=O(\epsilon)$ gives
\[
 N^{-3/2}\|\mathcal L(u|\Psi|^2)\|_2
 \le\sqrt S+C\lambda\int E\,d\mu+C_\lambda\epsilon .
\]
Here $C$ is independent of $\lambda$. Finally
$c_j(u|\Psi|^2)=\overline{(\Psi^2)_{k-j}}$ for $1\le j\le k$, so
\eqref{eq:target-product} yields
\[
 b_a+\int E\,d\mu-C_0\epsilon
 \le 2\sqrt{N^3 E_k(g)}
       \left(\sqrt S+C\lambda\int E\,d\mu+C_\lambda\epsilon\right).
\]
Choose $\lambda$ sufficiently small in terms of $A_0$ to absorb
the integrated excess. This proves \eqref{eq:target-lower} since
$4C_1 S=1$ and $a=|c_{-1}(g)|/|F'(0)|+O(\log N/N)$.
Pass to all relaxed traversals by the approximation above, using
a common energy bound $A_0+1$. Since $a\le1$, the lower and
upper limits agree.

\paragraph{Equality in the limit.}
For asymptotically minimizing traversals the disk construction,
which used only the energy bound, gives $a\to1$. On a further
subsequence $\chi'(0)\to\bar\xi$ with $|\xi|=1$, so $\chi$ tends
locally uniformly to $\bar\xi z$ by Schwarz's lemma and compactness.
Thus the Poisson extensions tend locally uniformly to $F(\xi\bar z)$.
This gives weak $L^2$ convergence by Fourier coefficients and
boundedness. Choose a measurable supporting normal along the
limiting traversal. The integral of the support gap against
that normal tends to zero by weak convergence. Under strict
convexity the gap has a positive minimum away from each fixed
neighborhood of the contact point, uniformly over all supporting
pairs by compactness. This proves convergence in measure and
hence in $L^2$, completing Theorem~\ref{thm:convex-targets}.

\subsection{Uniform bounds using only the distance to the boundary}

The constants in \eqref{eq:target-lower} depend on the target.
We first give an explicit estimate valid at every degree. We then
recover the sharp uniform leading constant without any upper
bound on the diameter.

\begin{corollary}[All convex targets at finite degrees]\label{cor:target-uniform}
For every bounded convex domain $\Omega$ containing zero and
$N=k+1\ge2$,
\[
 \delta_k(\Omega)\ge
 \frac{d_\Omega^2}{1+16\min\{\sum_{j=1}^k j^2,\,N^3/7+N/10\}},
 \qquad d_\Omega=\operatorname{dist}(0,\partial\Omega).
\]
\end{corollary}
\begin{proof}
For a staircase as in Lemma~\ref{lem:target-pressure},
$1-\cos(s-t)\le2$ and the disk of radius $d_\Omega$ inside
$\Omega$ give
\[
 W(t)\ge\tfrac12 J_{u(t)}(c_0(g))
       \ge\tfrac12(d_\Omega-|c_0(g)|).
\]
Integrate against the probability $\mu$ and use \eqref{eq:target-product}
to obtain
\[
 d_\Omega\le |c_0(g)|+4\sum_{j=1}^k j|c_j(g)|\,|(\Psi^2)_{k-j}|.
\]
By Cauchy--Schwarz it suffices to bound
$\sum_{j=1}^k j^2|(\Psi^2)_{k-j}|^2$. The first bound follows from
$|(\Psi^2)_{k-j}|\le\|\Psi\|_2^2=1$. For the second, write
$\Psi(z)=\sum_{i\ge0}a_i z^i$. We weight the terms with a given
index sum so that the correction in the total bound is a
nonpositive square.

Put $h=1/N$, $x_i=(i+1/2)h$, $X_i=\min(x_i,1/2)$ and
\[
 W_{ij}=\tfrac17+h^2/10-\tfrac65(X_i-1/6)(X_j-1/6).
\]
Then $1/105\le W_{ij}\le 1/7+1/40+1/15<1/4$.
For $i+j=l<k$ write $t=(l+1)h$, $f(t)=t(1-t)^2$.
We claim $f(t)\operatorname{avg}_{i+j=l}W_{ij}^{-1}\le1$.
Indeed $W_{ij}\ge A=1/7+h^2/10-3(t-1/3)^2/10$.
For products of like sign use $x_i+x_j=t$ and bound the product
by the square of the mean before capping, since capping can only
reduce a positive product. For $t\ge1/2$ we have $f(t)\le A$ by
\[
 f(t)+3(t-1/3)^2/10-2/15=(t-1)(t-1/2)(t-1/5)\le0.
\]
For $t\le1/2$ the cap is inactive, and
$W_{ij}=A+3(x_i-x_j)^2/10$. Since
$\operatorname{avg}(x_i-x_j)^2=(t^2-h^2)/3$, we get
\[
 A\operatorname{avg}W_{ij}^{-1}
 =1-\tfrac3{10}\operatorname{avg}((x_i-x_j)^2/W_{ij})
 \le 1-\tfrac25(t^2-h^2).
\]
As $2f/5<1/10$, it remains to show
$f(1-2t^2/5)+3(t-1/3)^2/10\le1/7$.
Writing $\Delta=t-1/3$, subtract the left side from $4/27$ to get
$(7/10-\Delta)\Delta^2+2ft^2/5$.
For $|\Delta|\ge1/10$ its first term exceeds $1/189$.
Otherwise $f>0.135$ by the endpoint values, and
$(8/15)\Delta^2+0.054t^2\ge24/4405>1/189$ by completing the square.

Since $(k-l)^2(l+1)=N^3 f(t)$, weighted Cauchy--Schwarz on
each diagonal gives
\[
 \sum_{l<k}(k-l)^2|(\Psi^2)_l|^2
 \le N^3\sum_{i,j\ge0} W_{ij}|a_i a_j|^2
 \le N^3(1/7+h^2/10).
\]
The deleted term is a nonnegative multiple of
$(\sum_i(X_i-1/6)|a_i|^2)^2$. Staircase approximation at fixed
degree completes the proof.
\end{proof}

\subsection{The sharp constant when the domain may vary}

\begin{theorem}[Uniform convex law]\label{thm:uniform-convex-law}
For $N=k+1$, uniformly over all bounded convex domains
containing zero,
\[
 N^3\delta_k(\Omega)/d_\Omega^2\ge C_1/4-O(1/\log N).
\]
The sharp uniform constant satisfies
\[
 \lim_{k\to\infty} k^3\inf_\Omega
      \frac{\delta_k(\Omega)}{d_\Omega^2}=\frac{C_1}{4}.
\]
\end{theorem}
\begin{proof}
Normalize $d_\Omega=1$ by dilation. We again work with the
staircases of Lemma~\ref{lem:target-pressure}. Assume
$N^3 E_k(g)\le A_0$ for some fixed $A_0>C_1$ and take $N$
large. Constants below may depend on $A_0$ alone. Put
\[
 a=\tfrac12(1-|c_0(g)|),\quad X(t)=W(t)-a,\quad
 T=\int X\,d\mu,\quad L=\log N .
\]
Then $X\ge0$ by the preceding proof, $a=1/2+O(N^{-3/2})$ and
$a+T=O(1)$ by \eqref{eq:target-product}.

\paragraph{Comparing two normals.}
For two plateau points $t_1,t_2$ with circular separation at most
$2N^{-1/2}$, write $\xi_i=e^{it_i}$, $u_i=u(t_i)$,
$W_i=W(t_i)$, $X_i=X(t_i)$ and
\[
 p_i(\zeta)=J_{u_i}(g(\theta)),\qquad
 d_i=|\zeta-\xi_i|,\qquad \zeta=e^{i\theta}.
\]
The functions $p_i$ are nonnegative and
$2a\le\int p_i\,dm\le2W_i$ since
$W_i=\int 2p_i/d_i^2\,dm$. We will show
\begin{equation}\label{eq:uniform-normal}
 |u_1-u_2|^2\le C\big(L^{-2}+(X_1+X_2)/L\big).
\end{equation}
The key is to compare the positive Fourier modes of the two support
gaps at the same interior point. After rotation their dependence
on the unmeasured negative modes of $g$ cancels.

For $N^{-1/3}\le h\le N^{-1/6}$ put $z=(1-h)\xi_1$ and
\[
 D_i(z)=\int\frac{2\zeta z}{(\zeta-z)^2}p_i(\zeta)\,dm(\theta)
       =2\sum_{j\ge1}j c_j(p_i)z^j .
\]
For $1\le j\le k$ use
$2c_j(p_i)=-\bar u_i c_j(g)-u_i\overline{c_{-j}(g)}$.
For larger $j$ bound $|c_j(p_i)|$ by $2W_i$. Thus
\[
 \left|D_1(z)/u_1-D_2(z)/u_2\right|
 \le C(Nh)^{-3/2}+C(W_1+W_2)N^{-2}.
\]
Indeed $\sum j^2|z|^{2j}=O(h^{-3})$ and
$\sum_{j\ge N}j|z|^j\le C N^2 e^{-Nh}$ in this range.

\paragraph{A common scale.}
Let $B_i(h)=\int_{d_i\ge h}2p_i/d_i^2\,dm$.
Since $\int_{d_i<h} p_i\,dm\le h^2 W_i/2$, we have
$B_i(h)\ge a-h^2 W_i/4$. We claim
\[
 |D_i(z)+B_i(h)|\le C\int
      \min\{(d_i/h)^2,h/d_i\}\frac{2p_i}{d_i^2}\,dm .
\]
For $d_i<h$ the kernel is bounded by $2/h^2$. For
$h\le d_i\le4h$ use the same bound and $2/d_i^2$. For
$d_i>4h$ the boundary kernel at $\xi_i$ equals $-2/d_i^2$.
Since $|z-\xi_i|\le2h$, the derivative on the intervening
segment is $O(d_i^{-3})$, proving the claim.

Integrate in $dh/h$ over the stated range. The integral of the
minimum over all positive scales is $3/2$, and the available
interval has logarithmic length $L/6$. Hence at one common $h$
the two errors sum to at most $C(W_1+W_2)/L$. Replacing $B_i(h)$
by $\widetilde B_i=\max(B_i(h),a)$ costs at most $h^2W_i/4$.
Consequently
\[
 a|u_1-u_2|
 \le |\widetilde B_1/u_1-\widetilde B_2/u_2|
 \le C(1+X_1+X_2)/L .
\]
The first inequality follows by squaring. Combining the second
with $|u_1-u_2|\le2$ gives \eqref{eq:uniform-normal}.

\paragraph{Averaging and absorption.}
Use the localization polynomial $H_0$ from the proof of
Theorem~\ref{thm:convex-targets} with width $N^{-1/2}$ and degree
$m=O(N^{1/2}L)$. Keep the notation $\mu_y,M_y,M_y^1,e_y$ there,
so $M_y^1$ is the mass outside the central arc. Choose the
normal at a plateau point where $X$ approaches its infimum on
the arc. By \eqref{eq:uniform-normal}, passing to that infimum,
\[
 e_y^2\le C M_y/L^2+(C/L)\int X\,d\mu_y+4 M_y^1 .
\]
Since $\int M_y\,dm(y)=1$ and $\int M_y^1\,dm(y)\le N^{-4}$,
Cauchy--Schwarz gives
\[
 \int\sqrt{M_y}e_y\,dm(y)\le C(L^{-1}+\sqrt{T/L}).
\]
The truncation estimate following \eqref{eq:target-average}
uses only the phase identity $u\Psi=z^k\bar\Psi$ and
Lemma~\ref{lem:target-discrete}. With $m/N=O(L^{-1})$ it gives
\[
 N^{-3/2}\|\mathcal L(u|\Psi|^2)\|_2
 \le \sqrt S+C(L^{-1}+\sqrt{T/L}).
\]
Thus \eqref{eq:target-product} implies
\[
 a+T\le 2\sqrt{N^3 E_k(g)}\sqrt S+C(L^{-1}+\sqrt{T/L}).
\]
Absorb $C\sqrt{T/L}\le T/2+C^2/(2L)$ and use $C_1=1/(4S)$.
This gives the claimed lower bound, which transfers to arbitrary
traversals by approximation at fixed degree and domain with the
common energy bound $A_0+1$.

For sharpness take disks of radius $R>1$ centered at $1-R$,
so $d_\Omega=1$. By Example~\ref{ex:ac-disks}, for each fixed $R$
the limit of $k^3\delta_k(\Omega)$ is $C_1(R/(2R-1))^2$.
Letting $R\to\infty$ after taking the upper limit in degree gives
the matching upper bound.
\end{proof}

\section{The nonnegative spectrum for arbitrary convex targets}
\label{sec:half-convex}
The upper endpoint of the measured band makes a geometric
difference. With no upper cutoff, the leading term depends on a
mean of the conformal speed. The minimum speed alone determined
the finite-window answer in Theorem~\ref{thm:convex-targets}.
We keep the traversal convention of Section~\ref{sec:convex-targets}.

\begin{theorem}\label{thm:half-convex}
Let $\Omega$ be any bounded convex domain containing zero and
$F\colon\mathbb D\to\Omega$ a conformal map with $F(0)=0$.
Write $z=e^{it}$, $dm=dt/(2\pi)$ and
$L=\int |F'(z)|^{2/3}\,dm$, using radial limits. For continuous
strictly increasing lifts $\phi$ of degree $k$, put
$g(t)=F(e^{i\phi(t)})$. Then
\[
 \lim_{k\to\infty} k^2\inf_\phi \sum_{j\ge0}|c_j(g)|^2
 =\frac{\pi^2}{6}L^3 .
\]
The same holds for the monotone relaxation and for the restriction
to relaxed staircases taking $k+1$ successive values once clockwise
around the boundary. If the scaled sums converge to this value,
then $\min_{|\xi|=1}\|g-F(\xi\bar z)\|_2\to0$.
\end{theorem}
\begin{proof}
Conjugate the traversal and write
$G(w)=\overline{F(\bar w)}$, $x=e^{-i\phi}$, $f=G(x)$,
$R=P_{\le0}f$ and $E=\|R\|_2^2$, with $P$ denoting Fourier
projection onto the indicated modes. Thus $E$ is precisely
the sum in the theorem. Let $K=\overline{G(\mathbb D)}$.
As in the finite window, smoothing the lift and mixing with
$kt$ gives $L^2$ approximation by traversals with smooth strictly
increasing lifts. Taking map errors $o(k^{-1})$ preserves the scaled
norm $k\sqrt E$ up to $o(1)$ and preserves the convergence
assertion. It suffices to prove the lower and rigidity bounds
for smooth lifts and the upper bound for relaxed staircases.

\paragraph{Projection against real oscillations.}
For real functions $q_k$ uniformly bounded in $L^\infty$ and
weakly null in $L^2$, any fixed $a\in L^\infty$ satisfies
\begin{equation}\label{eq:half-commute}
 \|P(aq_k)-aPq_k\|_2\longrightarrow0,\qquad
 \|P(aq_k)\|_2^2=\tfrac12\int |a|^2q_k^2\,dm+o(1),
\end{equation}
for either $P=P_{\ge0}$ or $P=P_{\le0}$. Indeed a trigonometric
polynomial commutes modulo finitely many Fourier coefficients.
Approximation in $L^4$ suffices by H\"older since $\|Pq_k\|_4$
is bounded. For the second assertion commute first with $a$ and
then with $|a|$ and use the conjugate symmetry of the real
function $|a|q_k$ whose mean tends to zero.
Here and below we use boundedness of these projections on
$L^{2m}$ for fixed positive integers $m$. For a real trigonometric
polynomial $v$ and the periodic Hilbert transform $\mathcal H$
of multiplier $-i\operatorname{sgn} j$, expand
$\int(v+i\mathcal Hv)^{2m}\,dm=(\int v\,dm)^{2m}$.
Isolating the last term and using H\"older on the other terms
bounds $\|\mathcal Hv\|_{2m}/\|v\|_{2m}$ for $v\ne0$, since
the resulting polynomial inequality has a leading term of
degree $2m$ and all other terms have smaller degree.
Density and separation into real and imaginary parts suffice.

\paragraph{Sampling at variable density.}
By \eqref{eq:target-turn} and the boundary estimates following
it, $G$ is absolutely continuous on the circle with speed
$D(t)=|G'(e^{it})|$ integrable and bounded below by a positive
constant. For fixed $\epsilon>0$ put
$a=D^{2/3}+\epsilon D$ and $M=\int a\,dm$. Partition the circle
into $n=k+1$ arcs of equal mass for $a\,dm$. On each take $x$
equal to $z$ at its midpoint. The complementary forward jumps of
$\phi$ give degree $n-1$. Write $\ell$ for the signed angular
displacement from each midpoint divided by the half-length $r_j$
of its arc. The mesh tends to zero, so $\ell$ is weakly null
in $L^2$ and $\ell^2$ tends weakly to $1/3$ by the averages on
each arc and continuous approximation. We have
\[
 n(f-G(z))=-i\pi M\,\frac{zG'(z)}{a(t)}\ell(t)+o_{L^2}(1).
\]
Indeed $nr_j\to\pi M/a(t)$ on the arcs containing a Lebesgue
point of $a$, and differentiation at $t$ gives the formula
almost everywhere. The left side is bounded by $2\pi M/\epsilon$
by integrating the speed over one arc, so dominated convergence
applies. By \eqref{eq:half-commute} and $P_{\le0}G(z)=0$,
\[
 n^2E\longrightarrow \frac{\pi^2 M^2}{6}
                          \int D^2/a^2\,dm .
\]
Taking $\epsilon\downarrow0$ gives the asserted upper bound since
$D^2/a^2\le D^{2/3}$.

\paragraph{Distribution of the image.}
For the lower bound assume $E=O(k^{-2})$. The distributions of
$f$ converge weakly on $\partial K$ to the image of $dm$ by $G$.
Indeed $Y=f-R$ has strictly positive frequencies and is uniformly
bounded in each fixed $L^{2m}$. For every fixed $j\ge1$,
$\int f^j\,dm=\int Y^j\,dm+O_j(\|R\|_2)=o(1)$ by factoring the
difference and using H\"older. The first integral on the right
vanishes by analytic dilation and passage to the boundary.
For $h_0=G^{-1}$ and $0<s<1$, $h_0(sw)^j$ is holomorphic on a
neighborhood of $K$. It admits uniform polynomial approximation
there on $K$ by Cauchy's formula on a slightly larger dilate
and Riemann sums. In detail, for any pole $\zeta$ outside $K$
there is a center $c$ with
$\max_{w\in K}|w-c|<|\zeta-c|$, by strict linear separation
and taking $c$ far in the opposite direction. Expand the Cauchy
kernel about $c$. Letting $s\uparrow1$ and using uniform
continuity of $h_0$ on $K$ proves uniform polynomial approximation
of $h_0^j$. Thus all positive moments of $x=h_0(f)$ tend to zero.
Since $|x|=1$, this proves the distribution assertion. In
particular, the limiting distribution has no atoms.

\paragraph{Selecting arcs with small turn.}
We claim that there are disjoint arcs $I_j$ of total normalized
length $1-o(1)$, number $N\le(1+o(1))k$ and mesh tending to zero
such that the maximum phase increment and maximum boundary turn
on these arcs both tend to zero. Fix $0<\delta,\eta<1/2$.
Cut at $\lceil k/(1-\delta)\rceil$ equal phase increments, then
refine by $\lceil\sqrt k\rceil$ equal angular cells. Discard
arcs of half-length $r<k^{-3/2}$ at a total cost $O_\delta(k^{-1/2})$.

On the central fraction $1-\eta$ of every remaining arc the
phase oscillation tends uniformly to zero. To see this, take
any sequence of these arcs with centers $t_0$ and use the
coordinates $t=t_0+ru$ for $-1<u<1$. Subtract integer multiples
of $2\pi$ from the phases to keep their initial values bounded.
By monotone subsequence selection they converge at continuity
points of a nondecreasing function $\alpha$ with oscillation
at most $2\pi(1-\delta)$. The limiting boundary values on
$(-1,1)$ are $G(e^{-i\alpha(u)})$.
On the whole real axis the rescaled traversals are bounded.
Pass to a weak-star limit in $L^\infty$. Its Poisson extension
to the upper half-plane is analytic. Indeed the Poisson extension
of each rescaling at $w$ is the disk Poisson extension evaluated
at $\exp(i(t_0+rw))$, by the Fourier series. The contribution
of $R$ there is $O(\|R\|_2/\sqrt r)=o(1)$ locally uniformly by
Cauchy--Schwarz. The analytic parts are locally bounded, and
the Poisson kernels are integrable tests for the weak-star limit.

This analytic limit has values in $K$ by convexity. If nonconstant,
it takes values in the interior, so composition with $h_0$ gives
a bounded analytic function with trace $e^{-i\alpha}$ on
$(-1,1)$. At a jump, rescale once more about the jump by
positive factors tending to zero. The Poisson formula and
dominated convergence give the Poisson extension of two constants
on the two half-lines. It is analytic by local boundedness and
takes values in a line segment, so the two constants coincide.
The increment bound excludes jumps of $2\pi$. The trace is
therefore continuous on the interval and the Poisson formula
gives continuous boundary extension there. Schwarz reflection
in the unit circle gives analytic continuation locally across
the interval. The boundary argument has nonnegative derivative
by the Cauchy--Riemann equations, since the inward derivative
of the log modulus is nonpositive. This forces $\alpha$ to be
constant. The same conclusion holds if the original limit was
constant, by injectivity of $G$ on the boundary and the increment
bound. Monotonicity then gives uniform convergence of the phases
on compact subintervals, proving the claimed oscillation bound.

Let $\eta,\delta$ tend to zero sufficiently slowly by a diagonal
choice. The retained central arcs now have vanishing image
diameter and boundary arclength by uniform continuity of the
boundary correspondence in arclength. To bound the turn, fix
$\tau>0$. The finite turning measure of the convex boundary
has only finitely many atoms of mass at least $\tau$. Remove
arcs whose images meet such points. Their total measure tends
to zero by the distribution assertion and the vanishing diameter.
On the rest the maximum turn has upper limit at most $\tau$,
by compactness applied to shrinking arcs for the measure with
these atoms deleted. A further diagonal choice gives the claim.

\paragraph{Pressure from the exterior of an arc.}
For $|v|=1$ write $J_v(p)=\sup_{y\in K}\Rea(\bar v(y-p))$.
On each $I_j$ let $t_j$ be the center, $r_j$ the half-length,
$v_j$ an outward unit normal at $f(t_j)$, and
$\ell_j(t)=(t-t_j)/r_j$ on $I_j$ and zero elsewhere.
Put $u_j=J_{v_j}(f)$. For all sufficiently large $k$,
\begin{equation}\label{eq:half-exterior}
 \int_{I_j^c}u_j\mathcal H\ell_j\,dm
 \le -2\Ima\int \bar v_j\ell_j R\,dm .
\end{equation}
Indeed, for $q=\bar v_j f$,
$\Ima q=\mathcal H\Rea q+2\Ima P_{<0}q+\Ima c_0(q)$.
Skew adjointness and $\int\ell_j\,dm=0$ give
\[
 \int\ell_j\Ima q\,dm
 =\int u_j\mathcal H\ell_j\,dm
      +2\Ima\int\bar v_j\ell_j R\,dm .
\]
Let $\sigma(t)$ be signed arclength traveled clockwise from
$t_j$ to $t$ and let $\theta$ bound the turn on the arc.
The clockwise unit tangent has direction within $\theta$ of
$-iv_j$ almost everywhere in arclength. Consequently the left
side is at most $-\cos\theta\,V_j$ for
$V_j=\int\ell_j\sigma\,dm\ge0$, and on $I_j$ we have
$u_j\le\sin\theta\,|\sigma|$.
Also $\int_{I_j}|\sigma|\,dm\le2V_j$ by monotonicity on each
half. The ramp satisfies
$\mathcal H\ell_j\ge-2/\pi$ inside and $\mathcal H\ell_j\ge0$
outside. Indeed center the arc at zero and write $r=r_j$.
Outside, pair $s$ and $-s$ and use the decrease of the cotangent
kernel between poles. Inside, subtract $t/r$ from $s/r$ in the
principal value integral. The difference contributes at least
$-2/\pi$ by $|v\cot(v/2)|\le2$ for $|v|\le\pi$. The remaining term
is $(t/(\pi r))\log|\sin((t+r)/2)/\sin((t-r)/2)|\ge0$. Thus $\cos\theta\ge
(4/\pi)\sin\theta$ suffices for \eqref{eq:half-exterior}.

Pass to a subsequence with $k\sqrt E$ converging and $f$ converging
weak-star to $f_\infty$. This limit takes values in $K$ almost
everywhere and has only strictly positive frequencies.
Write $d$ for circle distance. Use continuous cutoffs
$K_h(s)=\chi(d(s,0)/h)/(1-\cos s)$, with $\chi$ nondecreasing,
zero through one and one from two onwards. Define
\[
 W_h(t,v)=\int K_h(s-t)J_v(f_\infty(s))\,dm(s).
\]
For fixed $h>0$, uniformly in the retained arcs,
\begin{equation}\label{eq:half-truncated}
 \int_{I_j^c}u_j\mathcal H\ell_j\,dm
 \ \ge\ \frac{r_j^2}{3\pi}\big(W_h(t_j,v_j)-o_h(1)\big)_+ .
\end{equation}
Indeed for $d(s,t_j)\ge h$ Taylor expansion of
$\cot((s-t_j-y)/2)$ in $y$ gives
\[
 \mathcal H\ell_j(s)
 =\frac{r_j^2}{3\pi(1-\cos(s-t_j))}+O_h(r_j^3).
\]
Here the first derivative at zero is $1/(1-\cos(s-t_j))$
and the first moment of the ramp is $r_j^2/(3\pi)$.
The omitted region has nonnegative integrand. The truncated
convolutions converge uniformly in centers and normals, since
the translates of $K_h$ form a compact family in $L^1$ and
the gap is affine in $f$.

\paragraph{Recovering boundary values before choosing weights.}
Sum \eqref{eq:half-exterior} and use disjointness and
Cauchy--Schwarz to bound the sum by $2\sqrt{E/3}$.
By \eqref{eq:half-truncated} and Cauchy--Schwarz in the $N$ arcs,
\[
 \frac{\pi}{3N}
 \left(\sum_j m(I_j)
     \sqrt{\big(\min_{|v|=1} W_h(t_j,v)-o_h(1)\big)_+}\right)^2
 \le 2\sqrt{E/3}.
\]
Thus $\int\sqrt{\min_v W_h(t,v)}\,dm(t)$ is bounded independently
of $h$, by continuity and the mesh and coverage estimates.
At any Lebesgue point where $f_\infty(t)$ is in the interior
of $K$ the minimum diverges as $h\downarrow0$. Indeed on the
annulus $2h\le d(s,t)\le4h$ the average of $f_\infty$ tends
to $f_\infty(t)$, so every average support gap stays bounded
below, and $K_h\ge c/h^2$. Fatou's lemma places $f_\infty$
on the boundary almost everywhere.

Inside the disk $f_\infty$ denotes its analytic extension.
It has value zero at zero and takes values in the interior of
$K$ by the maximum principle. Hence $X=h_0(f_\infty)$, where
$h_0=G^{-1}$, is inner with $X(0)=0$. Its boundary distribution
is uniform by the mean value identity on all positive powers.
Thus $f_\infty$ has precisely the limiting distribution of
$f$, giving norm convergence and therefore strong $L^2$
convergence. The normal $v(t)$ at $f_\infty(t)$ is unique
almost everywhere since the exceptional points are at most
countable. Extend the piecewise normals $v_j$ by one on the
omitted set. They converge in measure to $v(t)$, by the
vanishing image diameters and closedness of the normal relation.

\paragraph{Weighted projection and the exact constant.}
For a bounded nonnegative measurable $w$, let $w_j$ be its
mean on $I_j$ and set $q_k=\sum_j w_j\ell_j$ and
$T_k=\sum_j w_j\bar v_j\ell_j$. The piecewise means extended
by zero converge to $w$ in $L^2$ by continuous approximation.
The functions $q_k$ are real, uniformly bounded and weakly null,
with $\|q_k\|_2^2\to\int w^2\,dm/3$. Moreover
$T_k-\bar v q_k\to0$ in $L^2$. Hence
$\|P_{\ge0}T_k\|_2^2\to\int w^2\,dm/6$
by \eqref{eq:half-commute}. Summing \eqref{eq:half-exterior}
with weights $w_j$ gives an upper bound
$2\sqrt E\|P_{\ge0}T_k\|_2$ because $R$ is nonpositive in
frequency and the pairing $\int T_kR\,dm$ is bilinear.
On the left of \eqref{eq:half-truncated} use the same weights
and the preceding Cauchy--Schwarz estimate with $w_j$
inside the square root. Multiplying by $k$ and passing to
the limit gives
\begin{equation}\label{eq:half-weighted}
 \frac{\pi}{3}
 \left(\int\sqrt{w(t)W_h(t,v(t))}\,dm(t)\right)^2
 \le 2\lim_k(k\sqrt E)\left(\frac16\int w^2\,dm\right)^{1/2}.
\end{equation}
Here $N\le(1+o(1))k$ and the piecewise pressure values converge
in measure by uniform continuity for fixed $h$. By monotone
convergence the inequality holds with $W_h$ replaced by
$W=\lim_{h\downarrow0}W_h$.

\paragraph{Pointwise comparison even at a flat side.}
Put $a=|X'(0)|$. We claim that almost everywhere
\[
 W(t,v(t))\ge \frac{2}{1+a}|G'(X(e^{it}))|.
\]
For finite $W$ the Poisson formula gives
\[
 W(t,v(t))=\lim_{r\uparrow1}
 \frac{J_{v(t)}(f_\infty(re^{it}))}{1-r}.
\]
Indeed the kernel after division is
$(1+r)/((1-r)^2+2r(1-\cos(s-t)))$, dominated by a constant
times the limiting kernel for $r\ge1/2$. Each support gap
bounds the distance to the boundary from below.

For almost every $\zeta$ on the circle,
$\liminf_{z\to\zeta,\ |z|<1}|G'(z)|\ge|G'(\zeta)|$,
even for tangential approach. In the logarithmic potential
of \eqref{eq:target-turn}, the integrand
$-\log|1-ze^{-is}|$ is bounded below by $-\log2$.
Fatou gives the assertion since the boundary potential equals
the radial log modulus almost everywhere. Apply this at
$\zeta=X(e^{it})$, using the uniform distribution. As
$p_r=f_\infty(re^{it})\to G(\zeta)$, any closest boundary
point tends to the same point. On the segment from $p_r$ to
that point the inverse derivative has modulus at most
$1/(|G'(\zeta)|-o(1))$ by continuity of the inverse and the
preceding lower limit. Integrating gives
\[
 \operatorname{dist}(p_r,\partial K)
 \ge (|G'(\zeta)|-o(1))(1-|X(re^{it})|).
\]
Schwarz--Pick for $X(z)/z$ gives
$1-|X(re^{it})|\ge (1-r)(1+r)/(1+ar)$, proving the claim.

Use $w=\min(M,|G'(X)|^{1/3})$ in \eqref{eq:half-weighted} and
let $M\to\infty$. Since $\int |G'(X)|^{2/3}\,dm=L$, this yields
\[
 \lim_k k^2 E\ge\frac{\pi^2}{6}L^3
                   \left(\frac{2}{1+a}\right)^2 .
\]
This holds on every convergent subsequence considered above.
Equality at the upper constant forces $a=1$, so $X$ is a rotation.
The strong convergence and conjugation now give the stated
rigidity by subsequence compactness.
\end{proof}

\section{Moving windows on arbitrary convex boundaries}
\label{sec:convex-window-order}

Let $\Omega\subset\mathbb C$ be a bounded convex domain containing
zero, $d=\operatorname{dist}(0,\partial\Omega)$ and $F$ a conformal map of the
disk onto $\Omega$ fixing zero. For $1\le q\le k$ define
\[
 W_{k,\Omega}(q)=\inf_g\sum_{j=1-q}^k|c_j(g)|^2,\qquad
 c_j(g)=\int g(t)e^{-ijt}\,dm(t),\qquad dm=dt/(2\pi),
\]
where $g(t)=F(e^{i\phi(t)})$ and the continuous strictly increasing
lift $\phi$ gains $2\pi k$ per period. We can equivalently use
right-continuous nondecreasing lifts of that increment by smoothing
and mixing with a small positive fraction of $kt$ as in
Section~\ref{sec:convex-targets}. Positive boundary coordinates
such as polar angle or counterclockwise arclength normalized to
one turn give the same order of the values and the same degree.

\begin{theorem}\label{thm:convex-window-order}
There are absolute constants $c,C>0$ such that simultaneously
for every such $\Omega,k,q$,
\[
 c\,d^2\frac{q^2}{k^3}
 \le W_{k,\Omega}(q)\le C\,d^2\frac{q^2}{k^3}.
\]
In fact, with $w_j=4\max(j,0)+\max(q-|j|,0)$, one has
\[
 W_{k,\Omega}(q)\ge
 \frac{q^2d^2}{\displaystyle\max_{1-q\le j\le k}
                    (k+1-j)w_j^2}.
\]
\end{theorem}

We prove the two inequalities separately.
The upper construction first makes the entire window vanish at
degree $k+1$. Its vertices move clockwise through $q$ turns.
Deleting one plateau removes a positive turn. A derivative estimate
selects the plateau without using a bound on the perimeter.

\subsection{Testing the pressure with the negative modes}

First approximate a traversal by the staircases used in
Lemma~\ref{lem:target-pressure}, with supporting unit normals
$u(t)$, analytic factor $\Psi$ satisfying
$u\Psi=z^k\overline\Psi$ for $z=e^{it}$, and probability
$d\mu=|\Psi|^2dm$. Let $s_v=\sup_{x\in\Omega}\Re(\bar v x)$
and $J_v(x)=s_v-\Re(\bar v x)$ for $|v|=1$. The pressure on
each open plateau satisfies
\[
 W(t)=\int\frac{J_{u(t)}(g(s))}{1-\cos(s-t)}\,dm(s)
 \ge \frac12\int J_{u(t)}(g(s))
          \left|\sum_{a=0}^{q-1}e^{ia(s-t)}\right|^2 dm(s).
\]
Indeed the squared sum is $(1-\cos(q(s-t)))/(1-\cos(s-t))$
and the support gap is nonnegative. The constant term from
$s_{u(t)}$ contributes at least $qd/2$. Integrate against $\mu$
and use $\bar u|\Psi|^2=z^{-k}\Psi^2$. The upper estimate
\eqref{eq:target-product} for $\int W\,d\mu$ then gives
\[
 qd\le \Re\sum_{j=1-q}^k w_j c_j(g)(\Psi^2)_{k-j}.
\]
Write $\Psi(z)=\sum_{a\ge0}p_a z^a$. Cauchy--Schwarz on each
diagonal gives
$|(\Psi^2)_l|^2\le(l+1)\sum_{a+b=l}|p_a p_b|^2$.
Since $\sum_{a,b\ge0}|p_a p_b|^2=1$, a further Cauchy--Schwarz
in $j$ proves the stated lower estimate. Approximation at fixed
degree passes it to all traversals. The denominator is at most
$32k^3$ since $w_j\le4k$ and $k+1-j\le2k$.

\subsection{A centered staircase with an empty window}

\begin{lemma}\label{lem:convex-empty-window}
Suppose $\Omega$ is strictly convex. Set $N=k+q+1$ and
$m=N-2q=k+1-q>0$. There is a relaxed traversal $g$ of degree
$k+1$ with $N$ plateaus and $c_j(g)=0$ for $1-q\le j\le k$.
Its ordered jumps at $\tau_j=e^{i\theta_j}$ have the form
\[
 J_j=C_0\frac{\tau_j^k}{Q'(\tau_j)},\qquad
 Q(z)=\prod_{j=1}^N(z-\tau_j),\qquad C_0\ne0,
 \qquad 0<\theta_{j+1}-\theta_j\le 2\pi/m .
\]
Replacing the value on any one plateau by the preceding value
gives a relaxed traversal of degree $k$.
\end{lemma}
\begin{proof}
We modify the turn construction of
Lemma~\ref{lem:target-inscribed}. The polygon here may
intersect itself. All index conventions are cyclic, with
$\theta_{N+1}=\theta_1+2\pi$.

\paragraph{Nodes and jumps.}
Choose $0\le\beta_j<\pi$ with $\sum_j\beta_j=2\pi q$ and set
\[
 \theta_1=0,\qquad
 \theta_{j+1}-\theta_j=\frac{2(\pi-\beta_j)}m,\qquad
 a_j=\frac{\theta_{j+1}-\theta_j}{2\pi}.
\]
The gaps sum to $2\pi$. Start with $C_0=1$.
For $0\le r\le N-2$ the sum
$\sum_j \tau_j^r/Q'(\tau_j)$ vanishes by comparing the
coefficient of $z^{N-1}$ in polynomial interpolation. In
particular $\sum_j J_j=0$. Define vertices $v_j$ by
$v_j-v_{j-1}=J_j$ and $\sum_j a_jv_j=0$. Use $v_j$ on
$[\theta_j,\theta_{j+1})$. For each nonzero $l$ in the window,
\[
 2\pi i l c_l(g)=\sum_j J_j\tau_j^{-l}=0
\]
since $0\le k-l\le N-2$, and the centering fixes $c_0$.
These vertices depend continuously on $\beta$. Factoring the
node differences into sines gives
$\arg Q'(\tau_j)=(N-2)\theta_j/2+j\pi+\mathrm{const}$
modulo $2\pi$. Thus the change of direction from $J_j$ to
$J_{j+1}$ equals $m(\theta_{j+1}-\theta_j)/2-\pi=-\beta_j$
modulo $2\pi$, also across the cyclic seam.

\paragraph{Equalizing the gauges.}
Although this polygon can intersect itself, Steps 2--4 of
Lemma~\ref{lem:target-inscribed} require only the following facts.
When $\beta_j=0$, the consecutive jumps point in the same
direction, so $v_j$ is strictly between its neighbors. This
gives the same sign on the lower face, even for an edge through
zero, because the field uses the squared gauge. A gap collapses
exactly when $\beta_j\to\pi$. Individual jumps at a collision
diverge since $|\tau_j^k|=1$, while each complete cluster sum
stays bounded by the contour argument applied to $z^k/Q(z)$.
Finally the centering weights $a_j$ are the normalized gaps.
Thus the same block sum excludes boundary zeros, with average
turn $\bar\beta=2\pi q/N<\pi$ in the comparison field.
Dividing by the common positive gauge fixes $C_0$ and places
the vertices on $\partial\Omega$ while preserving the zero
coefficients.

\paragraph{Counting the turns.}
All $\beta_j$ are strictly between zero and $\pi$. Each ordered
triple $v_{j-1},v_j,v_{j+1}$ is therefore distinct and strictly
clockwise. By strict convexity this is its cyclic order on
the boundary. Let $x_j\in(0,1)$ be the clockwise polar angle
increment in turns from $v_{j-1}$ to $v_j$. Then
$x_j+x_{j+1}<1$. We verify $\sum_j x_j=q$. Move each vertex
along its ray to the unit circle using the bodies with gauges
$(1-s)\gamma+s|\cdot|$, $0\le s\le1$. These bodies remain
strictly convex and the cyclic order of each triple is unchanged.
The clockwise chord turns stay in $(0,\pi)$, and their sum,
a continuous multiple of $2\pi$ with integer multiplier, stays
equal to $2\pi q$. On the circle the turn at $v_j$ is
$\pi(x_j+x_{j+1})$ by the chord direction formula. This proves
the count. The complementary positive increments $1-x_j$ have
sum $N-q=k+1$. Suppressing the jump into plateau $j$ replaces
the two successive increments by $1-x_j-x_{j+1}>0$ and a
zero increment, losing exactly one turn.
\end{proof}

\subsection{Selecting a plateau uniformly in the target}

Rotate the target so that $d\in\partial\Omega$. The supporting
line there also supports the disk of radius $d$ centered at zero,
so $\Re z\le d$ throughout $\overline\Omega$. First suppose
$q/N\le1/12$ and $\Omega$ is strictly convex. For the staircase
in Lemma~\ref{lem:convex-empty-window}, interpolation at degree
$N-1=k+q$ gives
\[
 C_0=\sum_j J_j\tau_j^q=-2\pi i q c_{-q}(g).
\]
The function $d-\Re g$ is nonnegative of mean $d$, and
$c_q(g)=0$. Taking its coefficient at $-q$ yields
$|C_0|\le4\pi qd$.

Choose a constant $\xi$ of modulus one making
$T(t)=\xi e^{-iNt/2}Q(e^{it})$ real by the sine factorization.
Let $M=\|T\|_\infty\ge1$ by monicity. We use
$\|T''\|_\infty\le N^2M/4$. Indeed at any $t$ the even part
of $T(t+2u)$ as a function of $u$ equals $p(\cos u)$ for a
polynomial of degree at most $N$ bounded by $M$ on $[-1,1]$.
Then $4T''(t)=-p'(1)$ and $|p'(1)|\le N^2M$. To see the last
bound use the Lagrange basis $L_j$ at $\cos(j\pi/N)$ for
$0\le j\le N$. The product formula gives
$\operatorname{sgn} L_j'(1)=(-1)^j$. Hence
$\sum_j|L_j'(1)|$ is the derivative at $x=1$ of
$\sum_j(-1)^j L_j(x)=\cos(N\arccos x)$, which equals $N^2$.

From a point with $|T|=M$ the nearest zero is at distance
$0<\delta\le\pi/m$. Write $\tau_j$ for that node. The
derivative vanishes at the maximum in modulus and has modulus
$|Q'(\tau_j)|$ at the zero. At distance $s$ along the segment
from the maximum, its modulus is bounded by
$|Q'(\tau_j)|+(N^2M/4)\min(s,\delta-s)$ by using both endpoints.
Integration gives
\[
 M\le\delta |Q'(\tau_j)|+\frac{N^2M\delta^2}{16}.
\]
Since $N\delta\le6\pi/5<4$, this forces $|Q'(\tau_j)|\ge c_0 N$
with an absolute $c_0>0$. Replacing $v_j$ by $v_{j-1}$ costs at
most $a_j|J_j|\le 4\pi qd/(m c_0 N)$ in each Fourier coefficient.
The original coefficients vanish in the window. Squaring and
summing $N-1$ terms proves the upper bound in this range.

For a general body use the strictly convex unit balls of
$\gamma+\eta|\cdot|$, $\eta\downarrow0$. Their radial functions
converge uniformly to that of $\Omega$ and their distances to
the boundary tend to $d$. Transferring the degree-$k$ trials
radially to $\partial\Omega$ preserves their polar lifts and
changes the values uniformly by $o(1)$ for fixed $k,q,\Omega$.
This proves the same bound without strict convexity.

Finally suppose $q/N>1/12$. Write
$\overline\Omega\cap\R=[-R,d]$. Use $k+1$
equal cells, each taking the value $-R$ for the first fraction
$d/(d+R)$ and $d$ for the rest. The two positive half turns per
cell give degree $k+1$. The mean is zero and all nonzero modes
are multiples of $k+1$. Replacing the negative part of one cell
by $d$ loses one turn and changes each coefficient by at most
$d/(k+1)$. Thus
\[
 W_{k,\Omega}(q)\le\frac{(k+q)d^2}{(k+1)^2}.
\]
Here $k+1<11q$, which completes the uniform order estimate.

\section{A lower bound for expanding disks}\label{sec:disk-window}
For $R>1$ let $\Omega_R=\{w:|w-(1-R)|<R\}$. Every disk in this
family has $d_{\Omega_R}=1$. We write
$E_{k,q}(g)=\sum_{j=1-q}^k|c_j(g)|^2$ for the measured energy.
The next bound uses the increasing imaginary coordinate on the
right semicircle to control concentration on the left semicircle.
We will sharpen it when $q/k\to1$.

\begin{theorem}\label{thm:disk-window}
For every $1/2<\alpha\le1$ one has the joint bound
\begin{equation}\label{eq:disk-window-joint}
 \liminf_{\substack{k,R\to\infty\\ q/k\to\alpha}}
 kW_{k,\Omega_R}(q)\ \ge\ \frac38(2\alpha-1)^2 .
\end{equation}
\end{theorem}

\begin{proof}
Fix any sequence in \eqref{eq:disk-window-joint}. By passing to
a subsequence realizing the lower limit, we may suppose that
the scaled infima converge to a finite number. Take smooth
traversals with positive speed and energy within $k^{-2}$ of
the infimum. Indeed for each individual disk and degree we may
smooth a lift and mix it with a small fraction of $kt$ as in
Section~\ref{sec:convex-targets}. All subsequent estimates
use only
\[
 kE_{k,q}(g)\le M
\]
for some fixed $M$, besides the disk geometry, the degree and
the ratio assumption. We suppress the sequence index. Use
$dm=dt/(2\pi)$ on the circle, and also the coordinate
$x=kt/(2\pi)$ of period $k$, so $dm=dx/k$. We use the same
letters for functions in these two coordinates and indicate
the variable in derivatives.

\paragraph{The two semicircles.}
Write $g=1-\mu+ih$ and $H=h/\sqrt R$, with $\mu,h$ real.
Then
\begin{equation}\label{eq:disk-window-geometry}
 0\le\mu\le2R,\qquad h^2=\mu(2R-\mu),\qquad H^2\le2\mu .
\end{equation}
The preimage of the open left semicircle $\mu>R$ consists
of exactly $k$ disjoint arcs $I$ in the period, counting any
arc across the cut once. On each, $h$ decreases from $R$ to
$-R$. On the complementary arcs $h$ increases and $\mu\le H^2$.
These assertions follow by writing $g=1-R+R e^{i\theta}$
with $\theta$ increasing through $k$ turns.

Let $\Pi$ project onto the symmetric frequencies $|j|<q$.
By conjugation symmetry of the projection,
$\|\Pi(1-\mu)\|_2^2+\|\Pi h\|_2^2\le M/k$ in $dm$.
In particular, on any period in $x$,
\begin{equation}\label{eq:disk-window-low}
 \int |\Pi H|^2\,dx\le M/R,\qquad
 \sup_{a\in\R}\int_a^{a+1}(\mu+H^2)\,dx\le C_M .
\end{equation}
For the second bound let $F_s(t)=s^{-1}|\sum_{j=0}^{s-1}e^{ijt}|^2$
be the Fej\'er kernel of mean one. Its norm in $L^2(dm)$ is
at most $\sqrt{2s}$. Thus $F_q*\mu\le1+\sqrt{2qM/k}$, with
convolution in $dm$. On $|t|\le\pi/k$ one has
$F_q(t)\ge4q/\pi^2$ by the sine quotient. Center the kernel on
the given unit interval and use \eqref{eq:disk-window-geometry}.
It follows that the total length in $x$ of left arcs within
any unit interval is $O_M(1/R)$. In particular each such arc
has length less than one for large $R$.

\paragraph{A polynomial test with the prescribed frequencies.}
For each left arc choose its midpoint $t_I$ in the parameter.
Take
\[
 Q(t)=c\prod_I\sin((t-t_I)/2),\qquad P=|Q|^2,\qquad
 \int P\,dm=1
\]
with $c>0$. The signed function $Q$ is periodic or antiperiodic
and in $x$ its frequencies belong to $[-1/2,1/2]$, with the
convention $e^{2\pi i\xi x}$. The polynomial $P$ has integer
frequencies $|j|\le k$ in $t$, and $|c_j(P)|\le1$.
Set $s=k-q$ and
\[
 B(t)=\frac{s}{k}|1+e^{iqt}|^2 F_s(t),\qquad
 A=P-B*P,\qquad T=A-\frac{i}{k}\partial_t P ,
\]
where $B=0$ if $s=0$. Eventually $q>s$. By the formula
$c_j(F_s)=(1-|j|/s)_+$ for $s>0$ the coefficients of $B$ are
nonnegative, and bounded by $c_0(B)=2s/k<1$ since $B\ge0$.
For $q\le j\le k$ only the translate centered at $q$ can
contribute, giving $c_j(B)=1-j/k$ including the endpoint.
Consequently
\[
 c_0(A)=2q/k-1,\qquad
 c_j(T)=(1-c_j(B)+j/k)c_j(P).
\]
By evenness of $B$ the latter vanishes for $-k\le j\le-q$,
so the entire test lies in the measured window.
As $A,P$ are real,
\begin{equation}\label{eq:disk-window-test}
 \|T\|_2^2=\|A\|_2^2+k^{-2}\|\partial_t P\|_2^2
 \le\sum_{|j|\le k}(1+j^2/k^2)=\tfrac83 k+O(1).
\end{equation}
In the real part of $\int g\overline T\,dm$, the imaginary
coordinate gives $-\int h\partial_t P\,dm/k$. Integrating
by parts yields
\begin{equation}\label{eq:disk-window-pair}
 \Re\int g\overline T\,dm
 =2q/k-1-\int A\mu\,dm+\frac{1}{2\pi k}\int P\,dh .
\end{equation}
Here $dh$ is the signed differential over one period, with no
normalization. The left side is bounded in absolute value by
$\sqrt{E_{k,q}(g)}\|T\|_2=O_M(1)$. Since $A\le P$, we need
an upper bound on $\int P\mu\,dm$ and a lower bound on
the last term.

\paragraph{Control near the left arcs.}
Partition the $x$ period into $D_j=[j,j+1)$ for
$j\in\mathbb Z/k\mathbb Z$. With $d(j,l)$ the cyclic distance put
\[
 u_j=\frac1k\int_{D_j}P\,dx,\qquad
 w_j=\sum_l\frac{u_l}{(1+d(j,l))^4}.
\]
Then $\sum_j u_j=1$, all $w_j>0$, and $\sum_jw_j$ is bounded
by an absolute constant. For every integer $a\ge0$,
\begin{equation}\label{eq:disk-window-reproduce}
 |\partial_x^a Q(j+y)|\le C_a\sqrt{k w_j}(1+|y|)^2
 \qquad(y\in\R).
\end{equation}
In fact, extend $Q$ to the line by its finite exponential sum.
On the cell $j+n+[0,1)$, $n\in\mathbb Z$, its $L^2(dx)$ norm
is at most $\sqrt{k w_j}(1+|n|)^2$. Convolve on the line with
a Schwartz kernel whose Fourier transform is identically one
on $[-1/2,1/2]$. Differentiate the kernel and sum the cell
bounds using its rapid decay. This proves
\eqref{eq:disk-window-reproduce} for either parity of $k$.
In particular
\begin{equation}\label{eq:disk-window-cell}
 a_j:=\frac1k\int_{D_j}P\mu\,dx\le C_M w_j,\qquad
 \int P\mu\,dm=O_M(1)
\end{equation}
by \eqref{eq:disk-window-low}.

Write $dh=dh_+-dh_-$ for its positive and negative variations.
For an arc $I$ of length $\ell_I$ in $x$ with midpoint in $D_j$,
the midpoint zero and \eqref{eq:disk-window-reproduce} give
$\sup_I P\le C k w_j\ell_I^2$. The sum of $\ell_I$ over such
arcs is $O_M(1/R)$ since they lie in $[j-1,j+2]$ modulo the
period. Each has $dh_-$ mass $2R$. Therefore
\begin{equation}\label{eq:disk-window-variation}
 \frac{1}{2\pi k}\int P\,dh_-=O_M(R^{-1}),\qquad
 \frac{1}{2\pi k}\int P\,dh_+=O_M(1).
\end{equation}
The second bound follows by solving \eqref{eq:disk-window-pair}
for the positive term and using $A\le P$ and
\eqref{eq:disk-window-cell}. No separation of the left arcs
was used.

\paragraph{Selecting a cell if the real part has a loss.}
We claim
\begin{equation}\label{eq:disk-window-loss}
 \int P\mu\,dm=o(1).
\end{equation}
Otherwise pass to a subsequence with $\sum a_j\ge\delta>0$.
Define
\[
 v_l=\frac{1}{k}\int_{D_l}P\,|dH|,\qquad
 b_j=\sum_l\frac{v_l}{(1+d(j,l))^4}.
\]
By \eqref{eq:disk-window-variation},
$\sum b_j=O_M(R^{-1/2})$. The indices with
$b_j>R^{-1/4}w_j$ have total $w_j$ tending to zero, hence total
$a_j$ tending to zero by \eqref{eq:disk-window-cell}. Among the
remaining indices choose $j$ with
$a_j\ge c_\delta w_j$, where $c_\delta>0$ is fixed, using
the uniform bound on $\sum w_j$. Translate by this integer
and define on the line
\[
 U_k(y)=\frac{Q(j+y)}{\sqrt{k w_j}},\qquad
 V_k(y)=H(j+y),\qquad \mu_k(y)=\mu(j+y).
\]
For each fixed $L>0$ the choice of cell gives
\begin{equation}\label{eq:disk-window-selected}
 \int_0^1 |U_k|^2\mu_k\,dy\ge c_\delta,\qquad
 \int_{-L}^L |U_k|^2\,|dV_k|
 \le C_L b_j/w_j=o(1).
\end{equation}
For the second estimate take $k>2L+2$ and sum over the cells
meeting the translated interval.

\paragraph{The two limiting spectra.}
By \eqref{eq:disk-window-reproduce} and
\eqref{eq:disk-window-low}, take a common subsequence with
$U_k\to U$ smoothly on compact sets and $V_k\rightharpoonup V$
weakly in $L^2$ on compact intervals. These convergences also
hold in tempered distributions by the uniform polynomial bounds
for $U_k$ and the uniform unit-interval $L^2$ bounds for $V_k$.
The first inequality in \eqref{eq:disk-window-selected} and the
bound on $\int_0^1\mu_k$ imply $U\ne0$. Use the transform
$\widehat f(\xi)=\int f(y)e^{-2\pi i\xi y}\,dy$.
The finite sums giving $U_k$ show that
$\operatorname{supp}\widehat U\subset[-1/2,1/2]$. Thus $U$
extends to an entire function, by applying the compactly
supported distribution $\widehat U$ to the exponential with
a smooth cutoff equal to one near its support.

Also $\widehat V$ vanishes on $(-\alpha,\alpha)$. Indeed for
a Schwartz test function with spectrum compactly contained
in that interval, its periodization of period $k$ has only modes
$|j|<q$ eventually, by integration over the line. Its $L^2(dx)$
norm over a period is bounded independently of $k$ by rapid
decay. The pairing with $V_k$ over the line is thus bounded
by $O(\sqrt{M/R})$ by \eqref{eq:disk-window-low}, since translation
preserves the projected norm. This proves the claimed gap.

\paragraph{Eliminating jumps of the limit.}
The real zeros of $U$ are isolated. On any compact interval
avoiding them, $|U_k|$ is eventually bounded below. By
\eqref{eq:disk-window-selected} the variation of $V_k$ there
tends to zero. Weak convergence of the averages then gives
uniform convergence to a constant on that interval. Hence $V$
is constant on each complementary interval and its distributional
derivative $V'$ is locally a sum of point masses at the zeros,
with weights the jumps.

Fix one real zero $r$ of multiplicity $p$. Take a Schwartz
function $\psi$ with $\psi(0)=1$ and spectrum in
$[-\eta,\eta]$, $0<\eta<\alpha-1/2$. The test function
\[
 D(y)=\frac{U(y)\psi(y-r)}{(y-r)^p}
\]
is Schwartz by removal of the singularity and the derivative
bounds in \eqref{eq:disk-window-reproduce}. Its spectrum lies
in $[-1/2-\eta,1/2+\eta]$. Indeed multiplication by $(y-r)^p$
gives a product with spectrum in that interval by convolution.
After translating $r$ to zero, the $p$-th derivative of the
Fourier transform of the translated $D$ therefore vanishes
outside the interval. The resulting polynomials on the two
exterior rays vanish by rapid decay. The gap of $V$ implies
$\langle V',D\rangle=0$. On the other hand $D$ vanishes at
every other real zero and $D(r)\ne0$. To use the local jump
description first multiply $D$ by a smooth cutoff equal to one
on $[-L,L]$ and zero outside $[-2L,2L]$, obtained by dilation
of a fixed cutoff. These tests converge to $D$ in Schwartz
space, and for $L>|r|$ the only contribution is the jump at
$r$ times $D(r)$. Thus this jump vanishes. It follows that
$V$ is constant on the line and the spectral gap gives $V=0$.

Finally remove small open neighborhoods of the finitely many
real zeros of $U$ in $[0,1]$. On the remaining compact set
$V_k\to0$ uniformly by the preceding variation argument.
There are no points of left arcs there for large $k$, since
every such point is within $O_M(1/R)$ of a zero of $U_k$ and
the first derivatives are locally bounded. Thus $\mu_k\le V_k^2$
on this compact set. On the removed neighborhoods the integral
of $|U_k|^2\mu_k$ within $[0,1]$ is bounded by $C_M$ times the
supremum of $|U_k|^2$ there. Letting $k$ tend to infinity and
then shrinking the neighborhoods contradicts
\eqref{eq:disk-window-selected}. This proves
\eqref{eq:disk-window-loss}.

\paragraph{The joint estimate.}
For $q/k\to\alpha>1/2$ the proof of \eqref{eq:disk-window-loss}
applies to every sequence of smooth positive-speed traversals
with $kE_{k,q}(g)$ bounded, regardless of the relative growth of
$R$ and $k$. We use this conclusion in Section~\ref{sec:disk-full}.

Equations \eqref{eq:disk-window-pair},
\eqref{eq:disk-window-variation} and \eqref{eq:disk-window-loss}
give
\[
 2q/k-1-o(1)\le\sqrt{E_{k,q}(g)}\,\|T\|_2 .
\]
Since $2\alpha-1>0$, squaring and using
\eqref{eq:disk-window-test} proves \eqref{eq:disk-window-joint}.
\end{proof}

\section{The sharp limit for expanding disks at full window ratio}
\label{sec:disk-full}

Keep the disks $\Omega_R$ and the window notation of
Section~\ref{sec:disk-window}. For the unweighted constant in
\eqref{eq:sharp-power}, Plancherel gives
\[
 2S_0=\sup_{\|f\|_{L^2[0,1]}=1}\|f*f\|_{L^2(\R)}^2 ,
\]
where $f$ is extended by zero. Indeed $a_f$ and $f*f$ have
Fourier transforms of the same modulus, and $|a_f|$ is even.
Thus the limit below is the reciprocal of the classical
unweighted extremum \cite[Theorems~2.1 and~3.1]{grr1969}.

\begin{theorem}\label{thm:disk-full}
For $1\le q\le k$ one has
\[
 \lim_{\substack{k,R\to\infty\\ q/k\to1}}
      k W_{k,\Omega_R}(q)=\frac{1}{2S_0}.
\]
The upper bound is attained to leading order by relaxed
traversals taking just the two values $1$ and $1-2R$.
\end{theorem}

In particular, for any $q=q(k)$ with $q/k\to1$, put
$L(k,R)=kW_{k,\Omega_R}(q(k))$. Then
\[
 \begin{aligned}
 \lim_{R\to\infty}\liminf_{k\to\infty} L(k,R)
 &=\lim_{R\to\infty}\limsup_{k\to\infty} L(k,R)\\
 &=\lim_{k\to\infty}\liminf_{R\to\infty} L(k,R)
 =\lim_{k\to\infty}\limsup_{R\to\infty} L(k,R)
 =\frac1{2S_0}.
 \end{aligned}
\]
Indeed the joint estimate holds whenever both parameters exceed
one threshold for a given accuracy. This implication alone leaves
existence of the inner limits at fixed parameters open.

The test in Section~\ref{sec:disk-window} uses both coordinates
to handle the unpaired modes. Once the loss against $P=|Q|^2$
is known to vanish, we can discard a short block of coefficients
at each end of $Q$. The remaining square tests the real coordinate
alone. In the reverse direction, the moments for the unweighted
problem prescribe the centers and lengths of short visits to the
far endpoint of the diameter.

\subsection{An unweighted estimate for finite vectors}

For $v=(v_0,\ldots,v_{n-1})$ extended by zero write
$d_r(v)=\sum_j v_{j+r}\bar v_j$. We will use
\begin{equation}\label{eq:disk-full-discrete}
 \max_{\|v\|_2=1}\sum_{r=1}^{n-1}|d_r(v)|^2
       =n(S_0+o(1)).
\end{equation}
For the lower bound take the positive normalized midpoint
samples of $u_0$ from Lemma~\ref{lem:convex-profiles}.
Their step embeddings with values $\sqrt n\,v_j$ on the $n$
equal cells converge to $u_0$ in $L^2$. Hence their correlations
at $r/n$, which equal $d_r(v)$, differ uniformly from
$a_{u_0}(r/n)$ by $o(1)$ by Cauchy--Schwarz. This gives the
bound by Riemann summation.

For the upper bound let $L>1$ and put
$\phi(x)=(1-|x|/L)_+\sin(\pi x)/(\pi x)$, with value one at zero.
In cycles per unit, $\widehat\phi$ is the convolution of the
indicator of $[-1/2,1/2]$ with the nonnegative kernel
$L(\sin(\pi L\xi)/(\pi L\xi))^2$ of integral one. Its translates
by integers sum to one almost everywhere, so
$\sum_{m\in\mathbb Z}|\widehat\phi(\xi+m)|^2\le1$.
Moreover $\widehat\phi$ converges in $L^4$ to that indicator by
the approximate identity property. Thus
$\|a_\phi\|_2^2=\|\widehat\phi\|_4^4=1+o_{L\to\infty}(1)$.
For unit $v$ the function
\[
 f_\theta(x)=\sum_j e^{ij\theta}v_j\phi(x-j)
\]
has norm at most one by Plancherel and periodization, and support
in an interval of length at most $n+2L$. Scaling the definition
of $S_0$ gives $\|a_{f_\theta}\|_2^2\le 2(n+2L)S_0$.
Since $a_{f_\theta}(s)=\sum_r e^{ir\theta}d_r(v)a_\phi(s-r)$,
averaging over $\theta$ gives
\[
 \|a_\phi\|_2^2\sum_{r\in\mathbb Z}|d_r(v)|^2
 \le 2(n+2L)S_0 .
\]
Use $L=\sqrt n$ for large $n$ and the symmetry of the two
halves to obtain \eqref{eq:disk-full-discrete}.

\subsection{Removing the unpaired modes}

Take any sequence as in Theorem~\ref{thm:disk-full} and smooth
positive-speed traversals $g=1-\mu+ih$ with $kE_{k,q}(g)\le M$.
It suffices to prove the lower bound for such sequences, by
approximation and passage to a finite lower limit as in
Theorem~\ref{thm:disk-window}. Write $\Pi$ for the orthogonal
projection onto $|j|<q$ and use $L^p$ norms in $dm=dt/(2\pi)$.
The symmetry of these modes gives
\[
 \|\Pi(1-\mu)\|_2^2+\|\Pi h\|_2^2\le E_{k,q}(g).
\]
Take $P,T$ from the proof of Theorem~\ref{thm:disk-window}.
Equations \eqref{eq:disk-window-pair},
\eqref{eq:disk-window-variation} and \eqref{eq:disk-window-loss}
give
\begin{equation}\label{eq:disk-full-loss}
 \int P\mu\,dm=o(1),\qquad
 1-o(1)\le\sqrt{E_{k,q}(g)}\,\|T\|_2
              \le 2\sqrt{M/k}\,\|P\|_2 .
\end{equation}
The last step uses $0\le c_j(B)\le1$ and $|j|\le k$ in the
multiplier of $T$.

The sine product $Q$ there gives $V(t)=e^{ikt/2}Q(t)$ with
frequencies $0,\ldots,k$, $\|V\|_2=1$ and $P=|V|^2$.
Set $s=k-q=o(k)$. Retain the indices $s+1,\ldots,k-s-1$
of $V$ in $U$, and write $Z=V-U$. For large $k$ the retained
interval is nonempty. We have
\[
 \|P\|_2\le\|V\|_\infty
 \le \sqrt{k+1}\,\|U\|_2+\sqrt{2(s+1)}\,\|Z\|_2 .
\]
Consequently $\|U\|_2$ is bounded below by a positive constant
depending only on $M$. Every difference between a retained
index and any index of $V$ has absolute value at most
$k-s-1=q-1$. Thus
\[
 \int |U|^2\mu\,dm
 \le \|U\|_2^2+\sqrt{M/k}\,\|U\|_\infty\|U\|_2=O_M(1).
\]
By Cauchy--Schwarz in the positive measure $\mu\,dm$ and
\eqref{eq:disk-full-loss}, $\int\bar U V\mu\,dm=o(1)$.
Also $\int\bar U Z\,dm=0$ by disjointness of the indices, so
\[
 \left|\int\bar U Z\mu\,dm\right|
 \le\sqrt{M/k}\,\|U\|_2\|Z\|_\infty
 \le \sqrt{2M(s+1)/k}=o(1).
\]
Subtracting yields $\int|U|^2\mu\,dm=o(1)$. Now the normalized
test $D=|U|^2/\|U\|_2^2$ has mean one and lies entirely in
the symmetric window. Parseval and \eqref{eq:disk-full-discrete}
on the $k+1$ indices, including zeros, give
\[
 1-o(1)=\int D(1-\mu)\,dm\le\sqrt{E_{k,q}(g)}\,\|D\|_2,
 \qquad \|D\|_2^2\le 1+2(k+1)(S_0+o(1)).
\]
This proves the claimed lower bound.

\subsection{A moment matrix with separated nodes}

For the upper bound set $n=k+1$, take the midpoint vector $v$
above and abbreviate $d_r=d_r(v)$,
$D_n=\sum_{r=1}^{k}d_r^2=n(S_0+o(1))$. Form the real symmetric
$n$ by $n$ matrix
\[
 B_{ij}=\begin{cases}
 d_{|i-j|}/(2D_n),&i\ne j,\\
 0,&i=j,
 \end{cases}
 \qquad 0\le i,j\le k .
\]
Its Rayleigh quotient on $v$ is one. Let $\lambda$ be the
reciprocal of its largest eigenvalue. Then $c\le\lambda\le1$
for large $n$, by the upper row sum bound from $|d_r|\le1$.
By positivity off the diagonal the top eigenvalue is simple
with a strictly positive eigenvector. The Toeplitz matrix
$G=I-\lambda B=(t_{i-j})$ is positive semidefinite of rank $k$,
where
\begin{equation}\label{eq:disk-full-moments}
 t_0=1,\qquad t_{-r}=t_r=-\lambda d_r/(2D_n)
 \quad(1\le r\le k),\qquad
 2\sum_{r=1}^k|t_r|^2=\frac{\lambda^2}{2D_n}.
\end{equation}

We need a uniform lower bound on the positive eigenvalues of
$G$. Put $B_*=\lambda B$. The midpoint convergence above and
strict positivity of $u_0$ show $d_r\ge c>0$ for
$0\le r\le3n/4$, since $a_{u_0}$ is continuous and positive
on $[0,3/4]$. For any two indices at least $n/2-O(1)$
intermediate indices have nonzero distances at most $3n/4$
from both. Thus every entry of $B_*^2$ is between $c/n$
and $C/n$ for large $n$. If $p$ is its positive unit Perron
vector with $B_*p=p$, then $p_i\le C/\sqrt n$ by
$p=B_*^2 p$. For a fixed $0<\epsilon<1$ small enough,
$B_*^2-\epsilon pp^t$ is entrywise nonnegative and maps $p$
to $(1-\epsilon)p$. Its spectral radius is $1-\epsilon$ by
conjugation with the diagonal matrix of $p$ and the row sum
bound. On $p^\perp$ it agrees with $B_*^2$. Consequently
the positive eigenvalues of $G$ belong to
$[1-\sqrt{1-\epsilon},2]$.

As in Lemma~\ref{lem:target-nodes}, represent $G$ by Gram
vectors $e_0,\ldots,e_k$ in complex dimension $k$. Their only
dependence up to scale has coefficients $p_i>0$, so the first
$k$ and the last $k$ vectors are both bases. Toeplitz symmetry
makes the shift $e_j\mapsto e_{j+1}$ between these bases
unitary. The vector $e_0$ is cyclic, so there are exactly $k$
distinct eigenvalues on the unit circle. The squared projection
norms of $e_0$ give positive masses $\rho_l$ summing to one.
Writing the angles with the sign giving the moments below
(the moments are real), we have
\[
 t_r=\sum_{l=1}^k\rho_l e^{-ir\theta_l}\quad (|r|\le k),
 \qquad G=XX^*,\qquad
 X_{jl}=\sqrt{\rho_l}\,e^{-ij\theta_l}\quad(0\le j\le k).
\]
All $k$ singular values of $X$ are therefore bounded above and
away from zero. Testing individual columns gives
$c\le n\rho_l\le C$. Applying $X$ to the difference of the
$l$-th and $m$-th coordinate vectors divided respectively by
$\sqrt{n\rho_l}$ and $\sqrt{n\rho_m}$, for $l\ne m$, gives
\[
 c\le \left(\frac1n\sum_{j=0}^k
       |e^{-ij\theta_l}-e^{-ij\theta_m}|^2\right)^{1/2}
 \le k\,\operatorname{dist}(\theta_l-\theta_m,2\pi\mathbb Z).
\]
Finally, the nonnegative Fej\'er kernel $F_n$ of
Section~\ref{sec:disk-window} gives
\[
 n\sum_l\rho_l^2
 \le\sum_{l,m}\rho_l\rho_m F_n(\theta_l-\theta_m)
 =1+2\sum_{r=1}^k(1-r/n)|t_r|^2\le1+C/k .
\]
In particular, writing $b_l=k\rho_l$, we have
\begin{equation}\label{eq:disk-full-weights}
 c\le b_l\le C,\qquad
 \sum_l(b_l-1)^2=k^2\sum_l\rho_l^2-k=O(1).
\end{equation}

\subsection{Recovering the moments on disks of finite radius}

On the arcs centered at $\theta_l$ of normalized lengths
$\rho_l/(2R)$ put $g=1-2R$ and elsewhere put $g=1$, choosing
right-continuous endpoint values. The separation and upper
mass bound ensure positive gaps between consecutive arcs for
all sufficiently large $R,k$ independently. Each arc and its
return use two positive half turns in the angle about the
center of the disk, so this is a relaxed traversal of degree
$k$. We have $c_0(g)=0$ and, with
$\operatorname{sinc}(x)=\sin(x)/x$ continued at zero,
\[
 -c_j(g)=\sum_l\rho_l e^{-ij\theta_l}
        \operatorname{sinc}\left(\frac{\pi j b_l}{2kR}\right)
     \quad (1\le j\le k).
\]
The estimate must be uniform even for $R$ growing arbitrarily
slowly relative to $k$. Estimating each sinc error separately
would cost $O(\sqrt{k}/R^2)$ in the norm of the coefficient
vector, whose natural scale is $k^{-1/2}$. Instead we separate
the common multiplier corresponding to equal masses and bound
the deviations using \eqref{eq:disk-full-weights}.
Write $y_j=\pi j/(2kR)$ and let
$\Delta_j=-c_j(g)-t_j\operatorname{sinc}(y_j)$.
By the sine series,
\[
 \Delta_j=\sum_{m\ge1}\frac{(-1)^m y_j^{2m}}{(2m+1)!}
              \sum_l\rho_l e^{-ij\theta_l}(b_l^{2m}-1).
\]
For each $m$ the inner vector on $1\le j\le k$ is the
restriction of $X$ applied to
$(\sqrt{\rho_l}(b_l^{2m}-1))_l$. By
\eqref{eq:disk-full-weights} and the uniform operator bound
on $X$ its norm is at most $C m C_0^{2m}/\sqrt k$, where
$C_0\ge1$ bounds all the $b_l$. Here we used
$|b_l^{2m}-1|\le2m C_0^{2m-1}|b_l-1|$. Summing the resulting
absolutely convergent norm bounds gives
$\|\Delta\|_2\le C/(R^2\sqrt k)$ for $R\ge1$.
Since $g$ is real, including both signs of every nonzero
frequency up to $k$ gives
\[
 \sqrt{k E_{k,q}(g)}
 \le \sqrt{2k}\left(\left(\sum_{j=1}^k |t_j|^2\right)^{1/2}
                  +\|\Delta\|_2\right)
 \le \sqrt{\frac{k}{2D_n}}+O(R^{-2})
\]
by \eqref{eq:disk-full-moments}. This proves the upper bound
and completes the proof of Theorem~\ref{thm:disk-full}.

\begin{corollary}[Rigidity in the measured band]
For smooth positive-speed traversals asymptotically attaining
Theorem~\ref{thm:disk-full}, keep $D$, $\Pi$, $\mu$ and $h$
from its lower bound. Then $\|D\|_2^2/k\to 2S_0$ and
\[
 k\|\Pi(1-\mu)-D/\|D\|_2^2\|_2^2+
 k\|\Pi h\|_2^2+
 k\sum_{j=q}^k|c_j(g)|^2\longrightarrow0.
\]
\end{corollary}
\begin{proof}
The first limit is forced by the two inequalities just before
the moment matrix construction and asymptotic equality in the
energy bound. Since $D$ is real with $\Pi D=D$, the displayed
sum equals
\[
 kE_{k,q}(g)+\frac{k}{\|D\|_2^2}
               \left(1-2\int D(1-\mu)\,dm\right).
\]
The integral tends to one by the same lower bound, giving the
claim. This concerns only the measured modes. The test $D$ may
depend on the traversal.
\end{proof}

\begin{corollary}\label{cor:disk-counterexample}
There exist $R_0,k_0$ and $\alpha_0<1$ such that whenever
$R\ge R_0$, $k\ge k_0$ and $\alpha_0\le q/k\le1$,
\[
 k W_{k,\Omega_R}(q)>\tfrac34>
 b_{\Omega_R}^2 k W_{k,\mathbb D}(q).
\]
In particular, for a fixed sufficiently large disk and a fixed
ratio in $(\alpha_0,1)$, the least conformal speed no longer
gives the multiplicative factor relative to the unit disk.
\end{corollary}
\begin{proof}
For a unit vector $f$ on $[0,1]$, Young's inequality gives
$\|a_f\|_2\le\|f\|_1\|f\|_2\le1$, so $2S_0\le1$. The joint
limit in Theorem~\ref{thm:disk-full} gives the first inequality.
For the unit disk the two-value trial at the end of
Section~\ref{sec:convex-window-order} gives $kW_{k,\mathbb D}(q)\le2$
for all $q$. By Example~\ref{ex:ac-disks},
$b_{\Omega_R}=R/(2R-1)\to1/2$, giving the other inequality.
\end{proof}

\section{Conclusion}\label{sec:conclusion}
For the finite window on a fixed convex target the leading coefficient uses only the
essential minimum of the conformal speed. The infimum of
$k^3\delta_k(\Omega)/d_\Omega^2$ over all convex targets tends
to $C_1/4$. An explicit choice of domain at each degree could
give a matching quantitative upper estimate.
A further question for fixed domains is how the
next term depends on the behavior of that speed near its minimum,
especially for boundaries with flat sides.

\section*{Declarations}
\subsection*{Use of artificial intelligence}
The author used Fable (Claude Code), Astra (OpenAI Codex)
and Deep Review (Google) to explore the problem, develop and review
the analytical arguments, check calculations and revise the manuscript.
The author takes full responsibility for the arguments and the text.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The Zenodo DOI for this article and its verification files is
\href{https://doi.org/10.5281/zenodo.25848637}{\texttt{10.5281/zenodo.25848637}}.
The proof of Corollary~\ref{cor:target-uniform} gives the
arithmetic for the capped weights. The accompanying script checks
these comparisons with exact rationals. Run the following command
from the root of the verification archive.
{\footnotesize
\begin{verbatim}
uv run --frozen --project verification/convex python \
    certificates/verify_convex.py
\end{verbatim}
}

\end{document}